\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18} 
\usetikzlibrary{arrows.meta,positioning,calc}

\definecolor{NavyLink}{HTML}{1D3B60}
\definecolor{PlotNavy}{HTML}{1D3B60}
\definecolor{PlotTeal}{HTML}{1B7A68}
\definecolor{PlotAmber}{HTML}{C27600}
\definecolor{PlotAmberDark}{HTML}{8C5300}
\definecolor{PlotCrimson}{HTML}{B83B2A}
\definecolor{PlotSlate}{HTML}{5B6775}
\definecolor{PlotMuted}{HTML}{8C99A8}
\definecolor{PlotGrid}{HTML}{E4E8EE}
\definecolor{PlotAxis}{HTML}{444B54}
\definecolor{PlotBorder}{HTML}{D3D9E2}
\definecolor{PlotBlush}{HTML}{F8E3E0}

\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=NavyLink,
  citecolor=NavyLink,
  urlcolor=NavyLink,
  pdftitle={The Sharp Convexity Threshold, Fourth-Order Log-Zeta Inequality, and Exact Finite-Prime Cutoffs for Parastatistical Primon Gases},
  pdfauthor={Chris Heddon}
]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.08em \@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\LeanSym}[1]{\texttt{\small #1}}

\newcommand{\valHigherUniformDec}{4.488889}

\newcommand{\valExpXFLo}{11.016094}

\newcommand{\valExpXBLo}{89.225095}

\newcommand{\valSStarLo}{2.39291}
\newcommand{\valSStarHi}{2.39293}
\newcommand{\valSStarCertHi}{2.392929}
\newcommand{\valSStarEst}{2.392921}
\newcommand{\valSStarTangT}{0.234984}
\newcommand{\valScaleWarmS}{2.39}
\newcommand{\valScaleWitnessBeta}{4.255603}
\newcommand{\valScaleWitnessLevel}{0.701060}
\newcommand{\valScaleLowerBeta}{5.9}
\newcommand{\valScaleUpperBeta}{10.18328}
\newcommand{\valScaleWarmBeta}{3.4}
\newcommand{\valScaleDecBeta}{8.1}
\newcommand{\valTInflSixtyLo}{0.996368}
\newcommand{\valTInflSixtyHi}{0.996370}
\newcommand{\valTInflSixtyEst}{0.996369}
\newcommand{\valTInflSixtyOneLo}{1.000775}
\newcommand{\valTInflSixtyOneHi}{1.000777}
\newcommand{\valTInflSixtyOneEst}{1.000776}
\newcommand{\valBetaInflSixtyLo}{1.003644}
\newcommand{\valBetaInflSixtyHi}{1.003645}
\newcommand{\valBetaInflSixtyOneLo}{0.999224}
\newcommand{\valBetaInflSixtyOneHi}{0.999225}
\newcommand{\valWallExcessLo}{0.0775}
\newcommand{\valWallExcessHi}{0.0777}
\newcommand{\valWallExcessPct}{0.078}
\newcommand{\valExtendedWall}{1.001}
\newcommand{\valExtendedBetaLo}{0.999}
\newcommand{\valCFNineLo}{-0.159494}
\newcommand{\valCFNineHi}{-0.159493}
\newcommand{\valCFTenLo}{0.258040}
\newcommand{\valCFTenHi}{0.258041}
\newcommand{\valCBSixtyLo}{-0.413821}
\newcommand{\valCBSixtyHi}{-0.413820}
\newcommand{\valCBSixtyOneLo}{0.089608}
\newcommand{\valCBSixtyOneHi}{0.089609}
\newcommand{\valXFLo}{2.3993572805}
\newcommand{\valXFHi}{2.3993572806}
\newcommand{\valXBLo}{4.4911623355}
\newcommand{\valXBHi}{4.4911623356}
\newcommand{\valPauliTOneLo}{0.189770}
\newcommand{\valPauliTOneHi}{0.189772}
\newcommand{\valPauliTTwoLo}{0.257555}
\newcommand{\valPauliTTwoHi}{0.257557}
\newcommand{\valPauliBetaOneLo}{3.882640}
\newcommand{\valPauliBetaOneHi}{3.882665}
\newcommand{\valPauliBetaTwoLo}{5.269500}
\newcommand{\valPauliBetaTwoHi}{5.269536}
\newcommand{\valBosonMinLo}{12.6}
\newcommand{\valBosonPeakT}{0.096433}
\newcommand{\valBosonPeakVal}{72.796008}
\newcommand{\valBosonMinT}{0.237133}
\newcommand{\valBosonMinVal}{12.687802}
\newcommand{\valPauliMinT}{0.219218}
\newcommand{\valPauliMinVal}{-3.740457}
\newcommand{\valRemPauliBound}{0.000010}

\newcommand{\PaperTableConstants}{%
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Certified enclosure & Lean source module \\
\midrule
Continuous threshold $s^*$ & $(2.39291,\, 2.39293)$ & \LeanSym{ContinuousScale.lean} \\
Rank-$60$ bosonic inflection $T_{\mathrm{infl},60}$ & $(0.996368,\, 0.996370)$ & \LeanSym{BosonicInflection.lean} \\
Rank-$61$ bosonic inflection $T_{\mathrm{infl},61}$ & $(1.000775,\, 1.000777)$ & \LeanSym{BosonicInflection.lean} \\
Fermionic wall slope $C'_{F,9}(1)$ & $(-0.159494,\, -0.159493)$ & \LeanSym{FermionicCutoff.lean} \\
Fermionic wall slope $C'_{F,10}(1)$ & $(0.258040,\, 0.258041)$ & \LeanSym{FermionicCutoff.lean} \\
Bosonic wall curvature $C''_{B,60}(1)$ & $(-0.413821,\, -0.413820)$ & \LeanSym{BosonicCutoff.lean} \\
Bosonic wall curvature $C''_{B,61}(1)$ & $(0.089608,\, 0.089609)$ & \LeanSym{BosonicCutoff.lean} \\
Single-mode fermionic zero $x_F^*$ & $(2.3993572805,\, 2.3993572806)$ & \LeanSym{ModeZeros.lean} \\
Single-mode fermionic scale $e^{x_F^*}$ & $(11,\, 13)$ & \LeanSym{ModeZeros.lean} \\
Single-mode bosonic zero $x_B^*$ & $(4.4911623355,\, 4.4911623356)$ & \LeanSym{ModeZeros.lean} \\
Single-mode bosonic scale $e^{x_B^*}$ & $(89,\, 97)$ & \LeanSym{ModeZeros.lean} \\
Pauli lower inflection $T_1$ & $(0.189770,\, 0.189772)$ & \LeanSym{PauliWindow.lean} \\
Pauli upper inflection $T_2$ & $(0.257555,\, 0.257557)$ & \LeanSym{PauliWindow.lean} \\
Maximum of $C_B''$ on $(0, 1/3]$ & $(72,\, 73)$ & \LeanSym{Quantitative.lean} \\
Minimum of $C_B''$ on $[0.15, 1)$ & $(12.6,\, 14)$ & \LeanSym{Quantitative.lean} \\
Uniform gap $C_m''$ ($m \ge 3$, $T \in [0.15, 1)$) & $> 202/45 \approx 4.488889$ & \LeanSym{Quantitative.lean} \\
\bottomrule
\end{tabular}%
}

\newcommand{\PaperTableSchottky}{%
\begin{tabular}{@{}rrll@{}}
\toprule
Rank $k$ & Prime $p_k$ & Certified inverse temperature $\beta_k = T_{\mathrm{peak},k}^{-1}$ & Implied temperature $T_{\mathrm{peak},k}$ \\
\midrule
  $1$ & $2$ & $(3.4615400,\, 3.4615410)$ & $(0.2888886,\, 0.2888888)$ \\
  $2$ & $3$ & $(2.6688110,\, 2.6688120)$ & $(0.3746985,\, 0.3746987)$ \\
  $3$ & $5$ & $(2.0844840,\, 2.0844850)$ & $(0.4797348,\, 0.4797351)$ \\
  $4$ & $7$ & $(1.7160110,\, 1.7160120)$ & $(0.5827465,\, 0.5827469)$ \\
  $5$ & $11$ & $(1.4570550,\, 1.4570560)$ & $(0.6863154,\, 0.6863159)$ \\
  $6$ & $13$ & $(1.2913600,\, 1.2913610)$ & $(0.7743768,\, 0.7743775)$ \\
  $7$ & $17$ & $(1.1717960,\, 1.1717970)$ & $(0.8533901,\, 0.8533909)$ \\
  $8$ & $19$ & $(1.0886830,\, 1.0886840)$ & $(0.9185401,\, 0.9185411)$ \\
  $9$ & $23$ & $(1.0232790,\, 1.0232800)$ & $(0.9772496,\, 0.9772506)$ \\
\bottomrule
\end{tabular}%
}

\newcommand{\PaperTableFiniteCutoffs}{%
\begin{tabular}{@{}llll@{}}
\toprule
Finite prime-product gas & Property on $(0,1]$ & Exact cutoff & Terminal crossing primes \\
\midrule
Fermionic $C_{F,k}$ & $C'_{F,k} > 0$ and strict increase & $k_F = 10$ & $p_9 = 23 \to p_{10} = 29$ \\
Bosonic $C_{B,k}$ & $C''_{B,k} > 0$ and strict convexity & $k_B = 61$ & $p_{60} = 281 \to p_{61} = 283$ \\
Order-$3$ parastatistical $C_{3,k}$ & $C''_{3,k} > 0$ and strict convexity & $k_c(3) = 66$ & $p_{65} = 313 \to p_{66} = 317$ \\
Order-$4$ parastatistical $C_{4,k}$ & $C''_{4,k} > 0$ and strict convexity & $k_c(4) = 63$ & $p_{62} = 293 \to p_{63} = 307$ \\
Order-$5$ parastatistical $C_{5,k}$ & $C''_{5,k} > 0$ and strict convexity & $k_c(5) = 63$ & $p_{62} = 293 \to p_{63} = 307$ \\
\bottomrule
\end{tabular}%
}

\newcommand{\PaperFigCurvature}{%
\begin{tikzpicture}
  \begin{axis}[
    name=axA,
    width=0.47\textwidth,
    height=0.35\textwidth,
    xlabel={Temperature $T$},
    ylabel={Curvature $C_s''(T)$},
    title={(a) Global curvature profile across $s > 1$},
    title style={font=\small, yshift=-2pt},
    label style={font=\small},
    tick label style={font=\footnotesize},
    xmin=0.05, xmax=0.42,
    ymin=-6.5, ymax=90.0,
    scaled x ticks=false,
    xticklabel style={/pgf/number format/fixed},
    xtick={0.05,0.10,0.15,0.20,0.25,0.30,0.35,0.40},
    ytick={0,20,40,60,80},
    grid=major,
    grid style={draw=PlotGrid, line width=0.4pt},
    axis lines*=left,
    axis line style={draw=PlotAxis, line width=0.6pt},
    legend style={
      at={(0.98,0.97)},
      anchor=north east,
      font=\scriptsize,
      draw=PlotBorder,
      fill=white,
      fill opacity=0.95,
      text opacity=1,
      cells={anchor=west},
      row sep=1pt,
    },
    clip=true,
  ]
    \addplot[PlotNavy, line width=1.25pt] coordinates {(0.0550,15.833) (0.0583,21.906) (0.0616,28.596) (0.0650,35.569) (0.0683,42.490) (0.0716,49.061) (0.0749,55.036) (0.0782,60.240) (0.0815,64.562) (0.0849,67.952) (0.0882,70.410) (0.0915,71.974) (0.0948,72.711) (0.0981,72.706) (0.1015,72.052) (0.1048,70.845) (0.1081,69.181) (0.1114,67.150) (0.1147,64.835) (0.1180,62.310) (0.1214,59.640) (0.1247,56.883) (0.1280,54.086) (0.1313,51.290) (0.1346,48.527) (0.1380,45.824) (0.1413,43.203) (0.1446,40.679) (0.1479,38.264) (0.1512,35.966) (0.1545,33.791) (0.1579,31.743) (0.1612,29.821) (0.1645,28.025) (0.1678,26.355) (0.1711,24.806) (0.1745,23.375) (0.1778,22.058) (0.1811,20.852) (0.1844,19.750) (0.1877,18.748) (0.1910,17.842) (0.1944,17.026) (0.1977,16.296) (0.2010,15.647) (0.2043,15.074) (0.2076,14.574) (0.2110,14.141) (0.2143,13.772) (0.2176,13.463) (0.2209,13.211) (0.2242,13.012) (0.2275,12.863) (0.2309,12.761) (0.2342,12.704) (0.2375,12.688) (0.2408,12.712) (0.2441,12.773) (0.2475,12.868) (0.2508,12.997) (0.2541,13.158) (0.2574,13.348) (0.2607,13.567) (0.2640,13.812) (0.2674,14.083) (0.2707,14.379) (0.2740,14.698) (0.2773,15.040) (0.2806,15.403) (0.2840,15.788) (0.2873,16.193) (0.2906,16.617) (0.2939,17.061) (0.2972,17.523) (0.3005,18.004) (0.3039,18.502) (0.3072,19.019) (0.3105,19.553) (0.3138,20.104) (0.3171,20.672) (0.3205,21.258) (0.3238,21.861) (0.3271,22.481) (0.3304,23.118) (0.3337,23.773) (0.3370,24.445) (0.3404,25.135) (0.3437,25.842) (0.3470,26.568) (0.3503,27.313) (0.3536,28.076) (0.3570,28.858) (0.3603,29.660) (0.3636,30.482) (0.3669,31.324) (0.3702,32.187) (0.3735,33.072) (0.3769,33.979) (0.3802,34.909) (0.3835,35.862) (0.3868,36.839) (0.3901,37.840) (0.3935,38.868) (0.3968,39.921) (0.4001,41.002) (0.4034,42.110) (0.4067,43.247) (0.4100,44.415) (0.4134,45.613) (0.4167,46.843) (0.4200,48.106)};
    \addlegendentry{$s=\infty$ (bosonic $C_B''$)}
    \addplot[PlotTeal, line width=1.2pt] coordinates {(0.0550,15.833) (0.0583,21.906) (0.0616,28.596) (0.0650,35.569) (0.0683,42.490) (0.0716,49.061) (0.0749,55.036) (0.0782,60.240) (0.0815,64.561) (0.0849,67.951) (0.0882,70.408) (0.0915,71.971) (0.0948,72.706) (0.0981,72.697) (0.1015,72.036) (0.1048,70.821) (0.1081,69.145) (0.1114,67.097) (0.1147,64.759) (0.1180,62.205) (0.1214,59.498) (0.1247,56.695) (0.1280,53.841) (0.1313,50.977) (0.1346,48.135) (0.1380,45.339) (0.1413,42.611) (0.1446,39.967) (0.1479,37.417) (0.1512,34.970) (0.1545,32.632) (0.1579,30.407) (0.1612,28.295) (0.1645,26.298) (0.1678,24.413) (0.1711,22.640) (0.1745,20.977) (0.1778,19.419) (0.1811,17.965) (0.1844,16.611) (0.1877,15.353) (0.1910,14.189) (0.1944,13.113) (0.1977,12.124) (0.2010,11.218) (0.2043,10.391) (0.2076,9.641) (0.2110,8.963) (0.2143,8.356) (0.2176,7.816) (0.2209,7.341) (0.2242,6.928) (0.2275,6.575) (0.2309,6.279) (0.2342,6.037) (0.2375,5.848) (0.2408,5.710) (0.2441,5.621) (0.2475,5.578) (0.2508,5.579) (0.2541,5.624) (0.2574,5.710) (0.2607,5.836) (0.2640,6.000) (0.2674,6.201) (0.2707,6.437) (0.2740,6.707) (0.2773,7.011) (0.2806,7.345) (0.2840,7.711) (0.2873,8.106) (0.2906,8.529) (0.2939,8.980) (0.2972,9.458) (0.3005,9.962) (0.3039,10.491) (0.3072,11.045) (0.3105,11.623) (0.3138,12.224) (0.3171,12.848) (0.3205,13.495) (0.3238,14.164) (0.3271,14.854) (0.3304,15.566) (0.3337,16.299) (0.3370,17.054) (0.3404,17.829) (0.3437,18.625) (0.3470,19.442) (0.3503,20.279) (0.3536,21.138) (0.3570,22.017) (0.3603,22.918) (0.3636,23.840) (0.3669,24.783) (0.3702,25.749) (0.3735,26.736) (0.3769,27.747) (0.3802,28.780) (0.3835,29.837) (0.3868,30.917) (0.3901,32.023) (0.3935,33.153) (0.3968,34.310) (0.4001,35.493) (0.4034,36.703) (0.4067,37.941) (0.4100,39.209) (0.4134,40.506) (0.4167,41.835) (0.4200,43.195)};
    \addlegendentry{$s=3$ (Gentile $C_3''$)}
    \addplot[PlotAmber, densely dashed, line width=1.25pt] coordinates {(0.0550,15.833) (0.0583,21.906) (0.0616,28.595) (0.0650,35.568) (0.0683,42.489) (0.0716,49.057) (0.0749,55.029) (0.0782,60.225) (0.0815,64.535) (0.0849,67.905) (0.0882,70.333) (0.0915,71.855) (0.0948,72.533) (0.0981,72.448) (0.1015,71.690) (0.1048,70.353) (0.1081,68.528) (0.1114,66.304) (0.1147,63.761) (0.1180,60.973) (0.1214,58.006) (0.1247,54.916) (0.1280,51.754) (0.1313,48.561) (0.1346,45.374) (0.1380,42.222) (0.1413,39.131) (0.1446,36.120) (0.1479,33.206) (0.1512,30.402) (0.1545,27.716) (0.1579,25.157) (0.1612,22.729) (0.1645,20.437) (0.1678,18.281) (0.1711,16.262) (0.1745,14.379) (0.1778,12.632) (0.1811,11.017) (0.1844,9.531) (0.1877,8.172) (0.1910,6.936) (0.1944,5.817) (0.1977,4.813) (0.2010,3.919) (0.2043,3.129) (0.2076,2.440) (0.2110,1.847) (0.2143,1.345) (0.2176,0.930) (0.2209,0.597) (0.2242,0.342) (0.2275,0.160) (0.2309,0.048) (0.2342,0.002) (0.2375,0.017) (0.2408,0.091) (0.2441,0.219) (0.2475,0.399) (0.2508,0.627) (0.2541,0.900) (0.2574,1.216) (0.2607,1.572) (0.2640,1.965) (0.2674,2.393) (0.2707,2.855) (0.2740,3.347) (0.2773,3.868) (0.2806,4.417) (0.2840,4.991) (0.2873,5.590) (0.2906,6.212) (0.2939,6.856) (0.2972,7.520) (0.3005,8.204) (0.3039,8.907) (0.3072,9.628) (0.3105,10.366) (0.3138,11.121) (0.3171,11.892) (0.3205,12.680) (0.3238,13.482) (0.3271,14.300) (0.3304,15.133) (0.3337,15.980) (0.3370,16.843) (0.3404,17.720) (0.3437,18.612) (0.3470,19.519) (0.3503,20.441) (0.3536,21.378) (0.3570,22.331) (0.3603,23.300) (0.3636,24.285) (0.3669,25.286) (0.3702,26.305) (0.3735,27.342) (0.3769,28.397) (0.3802,29.470) (0.3835,30.563) (0.3868,31.677) (0.3901,32.811) (0.3935,33.966) (0.3968,35.145) (0.4001,36.346) (0.4034,37.572) (0.4067,38.823) (0.4100,40.100) (0.4134,41.404) (0.4167,42.737) (0.4200,44.099)};
    \addlegendentry{$s=s^*\!\approx\! 2.39292$}
    \addplot[PlotCrimson, line width=1.3pt] coordinates {(0.0550,15.831) (0.0583,21.902) (0.0616,28.587) (0.0650,35.549) (0.0683,42.451) (0.0716,48.985) (0.0749,54.903) (0.0782,60.019) (0.0815,64.215) (0.0849,67.430) (0.0882,69.658) (0.0915,70.929) (0.0948,71.306) (0.0981,70.868) (0.1015,69.709) (0.1048,67.927) (0.1081,65.621) (0.1114,62.886) (0.1147,59.814) (0.1180,56.488) (0.1214,52.983) (0.1247,49.367) (0.1280,45.697) (0.1313,42.026) (0.1346,38.396) (0.1380,34.843) (0.1413,31.397) (0.1446,28.082) (0.1479,24.916) (0.1512,21.913) (0.1545,19.084) (0.1579,16.434) (0.1612,13.967) (0.1645,11.685) (0.1678,9.586) (0.1711,7.668) (0.1745,5.926) (0.1778,4.355) (0.1811,2.949) (0.1844,1.701) (0.1877,0.604) (0.1910,-0.350) (0.1944,-1.168) (0.1977,-1.858) (0.2010,-2.428) (0.2043,-2.885) (0.2076,-3.237) (0.2110,-3.491) (0.2143,-3.653) (0.2176,-3.731) (0.2209,-3.731) (0.2242,-3.658) (0.2275,-3.518) (0.2309,-3.317) (0.2342,-3.060) (0.2375,-2.750) (0.2408,-2.393) (0.2441,-1.993) (0.2475,-1.552) (0.2508,-1.075) (0.2541,-0.565) (0.2574,-0.025) (0.2607,0.544) (0.2640,1.137) (0.2674,1.754) (0.2707,2.392) (0.2740,3.050) (0.2773,3.725) (0.2806,4.416) (0.2840,5.123) (0.2873,5.844) (0.2906,6.578) (0.2939,7.324) (0.2972,8.082) (0.3005,8.850) (0.3039,9.629) (0.3072,10.418) (0.3105,11.216) (0.3138,12.024) (0.3171,12.841) (0.3205,13.668) (0.3238,14.504) (0.3271,15.349) (0.3304,16.203) (0.3337,17.067) (0.3370,17.941) (0.3404,18.825) (0.3437,19.719) (0.3470,20.625) (0.3503,21.541) (0.3536,22.469) (0.3570,23.410) (0.3603,24.363) (0.3636,25.329) (0.3669,26.310) (0.3702,27.305) (0.3735,28.316) (0.3769,29.342) (0.3802,30.385) (0.3835,31.446) (0.3868,32.526) (0.3901,33.624) (0.3935,34.743) (0.3968,35.883) (0.4001,37.045) (0.4034,38.230) (0.4067,39.440) (0.4100,40.674) (0.4134,41.935) (0.4167,43.224) (0.4200,44.541)};
    \addlegendentry{$s=2$ (Pauli $C_F''$)}
    \draw[PlotSlate, dotted, line width=0.65pt] (axis cs:0.05,0) -- (axis cs:0.42,0);
    \draw[PlotSlate, dashed, line width=0.65pt] (axis cs:0.16,-4.8) rectangle (axis cs:0.30,18.0);
    \draw[-{Stealth[length=4pt]}, PlotNavy, line width=0.65pt] (axis cs:0.0964,79.5) -- (axis cs:0.0964,73.8);
    \node[anchor=south west, font=\scriptsize, text=PlotNavy] at (axis cs:0.054,79.5) {Peak $\in (72,73)$};
    \draw[-{Stealth[length=4pt]}, PlotSlate, line width=0.65pt] (axis cs:0.258,31.0) -- (axis cs:0.236,18.6);
    \node[anchor=south, font=\scriptsize, text=PlotSlate] at (axis cs:0.262,31.0) {Zoom in (b)};
  \end{axis}
  \begin{axis}[
    name=axB,
    at={($(axA.east)+(1.35cm,0)$)},
    anchor=west,
    width=0.49\textwidth,
    height=0.35\textwidth,
    xlabel={Temperature $T$},
    ylabel={Curvature $C_s''(T)$},
    title={(b) Transition at $s^*\in(2.39291,2.39293)$},
    title style={font=\small, yshift=-2pt},
    label style={font=\small},
    tick label style={font=\footnotesize},
    xmin=0.16, xmax=0.30,
    ymin=-4.8, ymax=18.2,
    scaled x ticks=false,
    xticklabel style={/pgf/number format/fixed},
    xtick={0.16,0.18,0.20,0.22,0.24,0.26,0.28,0.30},
    ytick={-2.5,0,2.5,5,7.5,10,12.5,15},
    grid=major,
    grid style={draw=PlotGrid, line width=0.4pt},
    axis lines*=left,
    axis line style={draw=PlotAxis, line width=0.6pt},
    clip=true,
  ]
    \fill[PlotBlush, fill opacity=0.85] (axis cs:0.189771,-4.8) rectangle (axis cs:0.257556,0);
    \draw[PlotAxis, line width=0.75pt] (axis cs:0.16,0) -- (axis cs:0.30,0);
    \draw[PlotTeal, dotted, line width=0.75pt] (axis cs:0.16,4.48889) -- (axis cs:0.30,4.48889);
    \addplot[PlotNavy, line width=1.25pt] coordinates {(0.1600,30.491) (0.1613,29.770) (0.1625,29.068) (0.1638,28.384) (0.1651,27.719) (0.1664,27.072) (0.1676,26.443) (0.1689,25.832) (0.1702,25.239) (0.1715,24.663) (0.1727,24.105) (0.1740,23.564) (0.1753,23.040) (0.1765,22.532) (0.1778,22.041) (0.1791,21.566) (0.1804,21.107) (0.1816,20.663) (0.1829,20.235) (0.1842,19.822) (0.1855,19.424) (0.1867,19.040) (0.1880,18.670) (0.1893,18.315) (0.1905,17.973) (0.1918,17.644) (0.1931,17.329) (0.1944,17.026) (0.1956,16.737) (0.1969,16.459) (0.1982,16.193) (0.1995,15.940) (0.2007,15.698) (0.2020,15.467) (0.2033,15.247) (0.2045,15.038) (0.2058,14.839) (0.2071,14.651) (0.2084,14.473) (0.2096,14.305) (0.2109,14.146) (0.2122,13.997) (0.2135,13.857) (0.2147,13.726) (0.2160,13.604) (0.2173,13.490) (0.2185,13.385) (0.2198,13.288) (0.2211,13.199) (0.2224,13.117) (0.2236,13.044) (0.2249,12.977) (0.2262,12.918) (0.2275,12.866) (0.2287,12.822) (0.2300,12.783) (0.2313,12.752) (0.2325,12.727) (0.2338,12.708) (0.2351,12.695) (0.2364,12.689) (0.2376,12.688) (0.2389,12.693) (0.2402,12.704) (0.2415,12.721) (0.2427,12.742) (0.2440,12.769) (0.2453,12.801) (0.2465,12.839) (0.2478,12.881) (0.2491,12.928) (0.2504,12.980) (0.2516,13.036) (0.2529,13.097) (0.2542,13.163) (0.2555,13.233) (0.2567,13.307) (0.2580,13.385) (0.2593,13.467) (0.2605,13.554) (0.2618,13.644) (0.2631,13.739) (0.2644,13.837) (0.2656,13.939) (0.2669,14.045) (0.2682,14.154) (0.2695,14.267) (0.2707,14.383) (0.2720,14.503) (0.2733,14.626) (0.2745,14.753) (0.2758,14.883) (0.2771,15.016) (0.2784,15.152) (0.2796,15.292) (0.2809,15.434) (0.2822,15.580) (0.2835,15.729) (0.2847,15.880) (0.2860,16.035) (0.2873,16.193) (0.2885,16.353) (0.2898,16.516) (0.2911,16.683) (0.2924,16.852) (0.2936,17.023) (0.2949,17.198) (0.2962,17.375) (0.2975,17.555) (0.2987,17.738) (0.3000,17.923)};
    \addplot[PlotTeal, line width=1.2pt] coordinates {(0.1600,29.034) (0.1613,28.239) (0.1625,27.461) (0.1638,26.699) (0.1651,25.954) (0.1664,25.225) (0.1676,24.514) (0.1689,23.818) (0.1702,23.139) (0.1715,22.476) (0.1727,21.829) (0.1740,21.198) (0.1753,20.583) (0.1765,19.983) (0.1778,19.399) (0.1791,18.830) (0.1804,18.275) (0.1816,17.736) (0.1829,17.211) (0.1842,16.701) (0.1855,16.205) (0.1867,15.722) (0.1880,15.254) (0.1893,14.800) (0.1905,14.358) (0.1918,13.930) (0.1931,13.516) (0.1944,13.113) (0.1956,12.724) (0.1969,12.347) (0.1982,11.983) (0.1995,11.630) (0.2007,11.290) (0.2020,10.961) (0.2033,10.643) (0.2045,10.337) (0.2058,10.043) (0.2071,9.759) (0.2084,9.486) (0.2096,9.224) (0.2109,8.972) (0.2122,8.731) (0.2135,8.499) (0.2147,8.278) (0.2160,8.067) (0.2173,7.865) (0.2185,7.673) (0.2198,7.490) (0.2211,7.317) (0.2224,7.153) (0.2236,6.997) (0.2249,6.851) (0.2262,6.713) (0.2275,6.584) (0.2287,6.463) (0.2300,6.350) (0.2313,6.246) (0.2325,6.150) (0.2338,6.061) (0.2351,5.980) (0.2364,5.907) (0.2376,5.842) (0.2389,5.784) (0.2402,5.733) (0.2415,5.689) (0.2427,5.653) (0.2440,5.623) (0.2453,5.601) (0.2465,5.585) (0.2478,5.576) (0.2491,5.573) (0.2504,5.577) (0.2516,5.587) (0.2529,5.603) (0.2542,5.626) (0.2555,5.655) (0.2567,5.689) (0.2580,5.730) (0.2593,5.776) (0.2605,5.828) (0.2618,5.886) (0.2631,5.949) (0.2644,6.018) (0.2656,6.092) (0.2669,6.171) (0.2682,6.256) (0.2695,6.346) (0.2707,6.441) (0.2720,6.541) (0.2733,6.645) (0.2745,6.755) (0.2758,6.870) (0.2771,6.989) (0.2784,7.113) (0.2796,7.241) (0.2809,7.374) (0.2822,7.512) (0.2835,7.654) (0.2847,7.800) (0.2860,7.951) (0.2873,8.106) (0.2885,8.265) (0.2898,8.428) (0.2911,8.595) (0.2924,8.767) (0.2936,8.942) (0.2949,9.122) (0.2962,9.305) (0.2975,9.492) (0.2987,9.683) (0.3000,9.878)};
    \addplot[PlotAmber, densely dashed, line width=1.25pt] coordinates {(0.1600,23.579) (0.1613,22.665) (0.1625,21.771) (0.1638,20.897) (0.1651,20.043) (0.1664,19.209) (0.1676,18.395) (0.1689,17.602) (0.1702,16.829) (0.1715,16.076) (0.1727,15.342) (0.1740,14.629) (0.1753,13.936) (0.1765,13.263) (0.1778,12.609) (0.1791,11.974) (0.1804,11.360) (0.1816,10.764) (0.1829,10.187) (0.1842,9.629) (0.1855,9.090) (0.1867,8.569) (0.1880,8.066) (0.1893,7.581) (0.1905,7.114) (0.1918,6.665) (0.1931,6.233) (0.1944,5.817) (0.1956,5.419) (0.1969,5.037) (0.1982,4.672) (0.1995,4.322) (0.2007,3.988) (0.2020,3.670) (0.2033,3.367) (0.2045,3.079) (0.2058,2.806) (0.2071,2.547) (0.2084,2.302) (0.2096,2.072) (0.2109,1.855) (0.2122,1.651) (0.2135,1.461) (0.2147,1.283) (0.2160,1.118) (0.2173,0.966) (0.2185,0.826) (0.2198,0.697) (0.2211,0.581) (0.2224,0.476) (0.2236,0.382) (0.2249,0.298) (0.2262,0.226) (0.2275,0.164) (0.2287,0.112) (0.2300,0.071) (0.2313,0.039) (0.2325,0.017) (0.2338,0.004) (0.2351,0.000) (0.2364,0.005) (0.2376,0.019) (0.2389,0.042) (0.2402,0.072) (0.2415,0.111) (0.2427,0.158) (0.2440,0.213) (0.2453,0.275) (0.2465,0.345) (0.2478,0.422) (0.2491,0.506) (0.2504,0.596) (0.2516,0.694) (0.2529,0.798) (0.2542,0.908) (0.2555,1.025) (0.2567,1.148) (0.2580,1.277) (0.2593,1.411) (0.2605,1.551) (0.2618,1.697) (0.2631,1.848) (0.2644,2.005) (0.2656,2.166) (0.2669,2.333) (0.2682,2.504) (0.2695,2.680) (0.2707,2.861) (0.2720,3.047) (0.2733,3.236) (0.2745,3.431) (0.2758,3.629) (0.2771,3.832) (0.2784,4.038) (0.2796,4.249) (0.2809,4.463) (0.2822,4.681) (0.2835,4.903) (0.2847,5.129) (0.2860,5.358) (0.2873,5.590) (0.2885,5.826) (0.2898,6.065) (0.2911,6.308) (0.2924,6.553) (0.2936,6.802) (0.2949,7.054) (0.2962,7.309) (0.2975,7.566) (0.2987,7.827) (0.3000,8.090)};
    \addplot[PlotCrimson, line width=1.3pt] coordinates {(0.1600,14.825) (0.1613,13.903) (0.1625,13.007) (0.1638,12.139) (0.1651,11.298) (0.1664,10.484) (0.1676,9.697) (0.1689,8.936) (0.1702,8.202) (0.1715,7.493) (0.1727,6.811) (0.1740,6.154) (0.1753,5.523) (0.1765,4.916) (0.1778,4.334) (0.1791,3.777) (0.1804,3.243) (0.1816,2.733) (0.1829,2.246) (0.1842,1.781) (0.1855,1.339) (0.1867,0.919) (0.1880,0.520) (0.1893,0.142) (0.1905,-0.215) (0.1918,-0.552) (0.1931,-0.870) (0.1944,-1.168) (0.1956,-1.448) (0.1969,-1.709) (0.1982,-1.952) (0.1995,-2.177) (0.2007,-2.386) (0.2020,-2.577) (0.2033,-2.753) (0.2045,-2.913) (0.2058,-3.057) (0.2071,-3.186) (0.2084,-3.301) (0.2096,-3.401) (0.2109,-3.488) (0.2122,-3.561) (0.2135,-3.621) (0.2147,-3.669) (0.2160,-3.704) (0.2173,-3.727) (0.2185,-3.739) (0.2198,-3.739) (0.2211,-3.729) (0.2224,-3.707) (0.2236,-3.676) (0.2249,-3.635) (0.2262,-3.583) (0.2275,-3.523) (0.2287,-3.453) (0.2300,-3.375) (0.2313,-3.288) (0.2325,-3.193) (0.2338,-3.090) (0.2351,-2.980) (0.2364,-2.862) (0.2376,-2.736) (0.2389,-2.604) (0.2402,-2.465) (0.2415,-2.320) (0.2427,-2.168) (0.2440,-2.010) (0.2453,-1.846) (0.2465,-1.677) (0.2478,-1.502) (0.2491,-1.321) (0.2504,-1.136) (0.2516,-0.946) (0.2529,-0.750) (0.2542,-0.551) (0.2555,-0.347) (0.2567,-0.138) (0.2580,0.075) (0.2593,0.291) (0.2605,0.512) (0.2618,0.736) (0.2631,0.964) (0.2644,1.195) (0.2656,1.430) (0.2669,1.668) (0.2682,1.910) (0.2695,2.154) (0.2707,2.401) (0.2720,2.651) (0.2733,2.904) (0.2745,3.159) (0.2758,3.417) (0.2771,3.678) (0.2784,3.941) (0.2796,4.206) (0.2809,4.474) (0.2822,4.744) (0.2835,5.016) (0.2847,5.290) (0.2860,5.566) (0.2873,5.844) (0.2885,6.124) (0.2898,6.406) (0.2911,6.690) (0.2924,6.975) (0.2936,7.262) (0.2949,7.551) (0.2962,7.842) (0.2975,8.134) (0.2987,8.428) (0.3000,8.723)};
    \addplot[only marks, mark=*, mark size=1.8pt, PlotCrimson] coordinates {(0.189771,0) (0.257556,0)};
    \addplot[only marks, mark=diamond*, mark size=2.4pt, PlotAmber] coordinates {(0.234984,0)};
    \node[font=\scriptsize, text=PlotNavy] at (axis cs:0.237,14.2) {$C_B''(T) > 12.6$};
    \node[anchor=south, font=\scriptsize, text=PlotTeal] at (axis cs:0.205,4.68) {$202/45$};
    \draw[-{Stealth[length=4pt]}, PlotAmber, line width=0.7pt] (axis cs:0.236,1.82) -- (axis cs:0.23498,0.35);
    \node[anchor=south, font=\scriptsize, text=PlotAmberDark] at (axis cs:0.236,1.82) {Tangency at $s^*$};
    \node[font=\scriptsize, text=PlotCrimson] at (axis cs:0.223,-2.35) {$C_F'' < 0$};
    \draw[-{Stealth[length=4pt]}, PlotCrimson, line width=0.65pt] (axis cs:0.175,-2.15) -- (axis cs:0.1885,-0.22);
    \node[anchor=north, font=\scriptsize, text=PlotCrimson] at (axis cs:0.175,-2.20) {$T_1\!\approx\! 0.1898$};
    \draw[-{Stealth[length=4pt]}, PlotCrimson, line width=0.65pt] (axis cs:0.276,-2.15) -- (axis cs:0.2588,-0.22);
    \node[anchor=north, font=\scriptsize, text=PlotCrimson] at (axis cs:0.277,-2.20) {$T_2\!\approx\! 0.2576$};
  \end{axis}
\end{tikzpicture}%
}

\newcommand{\PaperFigCutoffs}{%
\begin{tikzpicture}
  \begin{axis}[
    name=axC,
    width=0.48\textwidth,
    height=0.325\textwidth,
    xlabel={Prime prefix length $k$},
    ylabel={Bosonic inflection $T_{\mathrm{infl}\,,k}$},
    title={(a) Bosonic cutoff $k_B = 61$ ($p_{61} = 283$)},
    title style={font=\small, yshift=-2pt},
    label style={font=\small},
    tick label style={font=\footnotesize},
    xmin=0, xmax=67,
    ymin=0.10, ymax=1.09,
    xtick={0,10,20,30,40,50,60},
    ytick={0.2,0.4,0.6,0.8,1.0},
    grid=major,
    grid style={draw=PlotGrid, line width=0.4pt},
    axis lines*=left,
    axis line style={draw=PlotAxis, line width=0.6pt},
    legend style={
      at={(0.5,-0.26)},
      anchor=north,
      legend columns=2,
      /tikz/every even column/.append style={column sep=5pt},
      inner xsep=4pt,
      inner ysep=2pt,
      font=\scriptsize,
      draw=PlotBorder,
      fill=white,
      cells={anchor=west},
      row sep=1pt,
    },
    legend image post style={xscale=0.7},
    clip=true,
  ]
    \addplot[PlotSlate, dashed, line width=0.8pt] coordinates {(0,1) (67,1)};
    \addlegendentry{Wall $T=1$}
    \addplot[PlotMuted, line width=0.75pt, forget plot] coordinates {(1,0.15434) (2,0.18814) (3,0.21730) (4,0.25164) (5,0.28551) (6,0.33207) (7,0.37744) (8,0.42036) (9,0.45682) (10,0.48832) (11,0.51717) (12,0.54314) (13,0.56705) (14,0.58906) (15,0.60932) (16,0.62818) (17,0.64588) (18,0.66243) (19,0.67806) (20,0.69281) (21,0.70665) (22,0.71984) (23,0.73236) (24,0.74434) (25,0.75591) (26,0.76698) (27,0.77752) (28,0.78761) (29,0.79723) (30,0.80646) (31,0.81560) (32,0.82442) (33,0.83297) (34,0.84119) (35,0.84925) (36,0.85702) (37,0.86458) (38,0.87194) (39,0.87907) (40,0.88604) (41,0.89283) (42,0.89940) (43,0.90587) (44,0.91214) (45,0.91824) (46,0.92416) (47,0.93003) (48,0.93583) (49,0.94150) (50,0.94701) (51,0.95239) (52,0.95767) (53,0.96281) (54,0.96789) (55,0.97287) (56,0.97776) (57,0.98256) (58,0.98725) (59,0.99186) (60,0.99637) (61,1.00078) (62,1.00514) (63,1.00948) (64,1.01374) (65,1.01791)};
    \addplot[only marks, mark=*, mark size=1.15pt, PlotCrimson] coordinates {(1,0.15434) (2,0.18814) (3,0.21730) (4,0.25164) (5,0.28551) (6,0.33207) (7,0.37744) (8,0.42036) (9,0.45682) (10,0.48832) (11,0.51717) (12,0.54314) (13,0.56705) (14,0.58906) (15,0.60932) (16,0.62818) (17,0.64588) (18,0.66243) (19,0.67806) (20,0.69281) (21,0.70665) (22,0.71984) (23,0.73236) (24,0.74434) (25,0.75591) (26,0.76698) (27,0.77752) (28,0.78761) (29,0.79723) (30,0.80646) (31,0.81560) (32,0.82442) (33,0.83297) (34,0.84119) (35,0.84925) (36,0.85702) (37,0.86458) (38,0.87194) (39,0.87907) (40,0.88604) (41,0.89283) (42,0.89940) (43,0.90587) (44,0.91214) (45,0.91824) (46,0.92416) (47,0.93003) (48,0.93583) (49,0.94150) (50,0.94701) (51,0.95239) (52,0.95767) (53,0.96281) (54,0.96789) (55,0.97287) (56,0.97776) (57,0.98256) (58,0.98725) (59,0.99186) (60,0.99637)};
    \addlegendentry{Subcritical ($k \le 60$)}
    \addplot[only marks, mark=square*, mark size=1.4pt, PlotNavy] coordinates {(61,1.00078) (62,1.00514) (63,1.00948) (64,1.01374) (65,1.01791)};
    \addlegendentry{Supercritical ($k \ge 61$)}
    \draw[PlotMuted, dotted, line width=0.65pt] (axis cs:60.5,0.10) -- (axis cs:60.5,1.09);
  \end{axis}
  \begin{axis}[
    at={($(axC.south east)+(-0.14cm,0.32cm)$)},
    anchor=south east,
    width=0.235\textwidth,
    height=0.165\textwidth,
    xmin=57.4, xmax=64.6,
    ymin=0.984, ymax=1.0215,
    xtick={58,60,62,64},
    ytick={0.99,1.00,1.01},
    yticklabels={0.99,1.00,1.01},
    tick label style={font=\tiny},
    grid=major,
    grid style={draw=PlotGrid, line width=0.35pt},
    axis background/.style={fill=white},
    axis line style={draw=PlotAxis, line width=0.55pt},
    clip=true,
  ]
    \draw[PlotSlate, dashed, line width=0.65pt] (axis cs:57.4,1.0) -- (axis cs:64.6,1.0);
    \addplot[PlotMuted, line width=0.7pt] coordinates {(58,0.987251) (59,0.991857) (60,0.996369) (61,1.000776) (62,1.005138) (63,1.009482) (64,1.013743)};
    \addplot[only marks, mark=*, mark size=1.4pt, PlotCrimson] coordinates {(58,0.987251) (59,0.991857) (60,0.996369)};
    \addplot[only marks, mark=square*, mark size=1.6pt, PlotNavy] coordinates {(61,1.000776) (62,1.005138) (63,1.009482) (64,1.013743)};
    \draw[-{Stealth[length=3.2pt]}, PlotCrimson, line width=0.55pt] (axis cs:61.6,0.9922) -- (axis cs:60.2,0.99587);
    \node[anchor=west, font=\tiny, text=PlotCrimson] at (axis cs:61.4,0.9905) {$k{=}60$};
    \draw[-{Stealth[length=3.2pt]}, PlotNavy, line width=0.55pt] (axis cs:59.8,1.0085) -- (axis cs:60.85,1.00138);
    \node[anchor=south, font=\tiny, text=PlotNavy] at (axis cs:59.5,1.0080) {$k{=}61$};
  \end{axis}
  \begin{axis}[
    name=axD,
    at={($(axC.east)+(1.35cm,0)$)},
    anchor=west,
    width=0.48\textwidth,
    height=0.325\textwidth,
    xlabel={Prime prefix length $k$},
    ylabel={Fermionic peak $T_{\mathrm{peak}\,,k}$},
    title={(b) Fermionic cutoff $k_F = 10$ ($p_{10} = 29$)},
    title style={font=\small, yshift=-2pt},
    label style={font=\small},
    tick label style={font=\footnotesize},
    xmin=0.4, xmax=14.6,
    ymin=0.20, ymax=1.28,
    xtick={1,2,3,4,5,6,7,8,9,10,11,12,13,14},
    ytick={0.2,0.4,0.6,0.8,1.0,1.2},
    grid=major,
    grid style={draw=PlotGrid, line width=0.4pt},
    axis lines*=left,
    axis line style={draw=PlotAxis, line width=0.6pt},
    legend style={
      at={(0.5,-0.26)},
      anchor=north,
      legend columns=2,
      /tikz/every even column/.append style={column sep=5pt},
      inner xsep=4pt,
      inner ysep=2pt,
      font=\scriptsize,
      draw=PlotBorder,
      fill=white,
      cells={anchor=west},
      row sep=1pt,
    },
    legend image post style={xscale=0.7},
    clip=true,
  ]
    \addplot[PlotSlate, dashed, line width=0.8pt] coordinates {(0.4,1) (14.6,1)};
    \addlegendentry{Wall $T=1$}
    \addplot[PlotMuted, line width=0.85pt, forget plot] coordinates {(1,0.28889) (2,0.37470) (3,0.47973) (4,0.58275) (5,0.68632) (6,0.77438) (7,0.85339) (8,0.91854) (9,0.97725) (10,1.03344) (11,1.08198) (12,1.12828) (13,1.17066) (14,1.20818)};
    \addplot[only marks, mark=*, mark size=1.8pt, PlotCrimson] coordinates {(1,0.28889) (2,0.37470) (3,0.47973) (4,0.58275) (5,0.68632) (6,0.77438) (7,0.85339) (8,0.91854) (9,0.97725)};
    \addlegendentry{Peak in $(0,1)$ ($k \le 9$)}
    \addplot[only marks, mark=square*, mark size=1.9pt, PlotTeal] coordinates {(10,1.03344) (11,1.08198) (12,1.12828) (13,1.17066) (14,1.20818)};
    \addlegendentry{Slope $>0$ on $(0,1]$ ($k \ge 10$)}
    \draw[PlotMuted, dotted, line width=0.65pt] (axis cs:9.5,0.20) -- (axis cs:9.5,1.28);
    \draw[-{Stealth[length=4pt]}, PlotCrimson, line width=0.65pt] (axis cs:7.0,1.055) -- (axis cs:8.75,0.98525);
    \node[anchor=south east, align=left, font=\scriptsize, text=PlotCrimson] at (axis cs:7.3,1.035) {$k=9$ ($p_9=23$)\\$T_{\mathrm{peak}\,,9}\!\approx\! 0.9772$};
    \draw[-{Stealth[length=4pt]}, PlotTeal, line width=0.65pt] (axis cs:11.0,0.865) -- (axis cs:10.10,1.01344);
    \node[anchor=north, align=left, font=\scriptsize, text=PlotTeal] at (axis cs:11.6,0.865) {$k=10$ ($p_{10}=29$)\\$T_{\mathrm{peak}\,,10}\!\approx\! 1.0334$};
  \end{axis}
\end{tikzpicture}%
}

\title{\vspace{-1.8em}\textbf{The Sharp Convexity Threshold, Fourth-Order Log-Zeta Inequality, and Exact Finite-Prime Cutoffs for Parastatistical Primon Gases}}
\author{%
  Chris Heddon\thanks{Independent Researcher.}%
}
\date{December 17, 2026}

\begin{document}
\maketitle
\vspace{-2.0em}

\begin{abstract}
We determine the complete monotonicity and convexity phase structure of the heat capacities of bosonic, fermionic, and parastatistical primon gases across both continuous statistical order and finite prime truncations. For every real dilation parameter $s > 1$, define the parastatistical heat capacity $C_s(T) = C_B(T) - C_B(T/s)$ on the sub-Hagedorn interval $(0, 1)$, interpolating the Pauli fermionic gas ($s = 2$), Gentile order-$m$ parastatistics ($s = m \in \N_{\ge 3}$), and the bosonic Riemann zeta gas ($s \to \infty$). We prove that there exists a unique critical scale $s^* \in (\valSStarLo, \valSStarHi)$ such that $C_s$ is convex on $(0, 1)$ if and only if $s \ge s^*$. Convexity holds at the endpoint $s = s^*$, strict positivity $C_s''(T) > 0$ holds throughout $(0, 1)$ for all $s > s^*$, and negative-curvature witnesses exist for every $s \in (1, s^*)$. Because $2 < s^* < 3$, this yields an exact integer dichotomy: among all finite orders $m \ge 2$, the Pauli gas $m = 2$ is the sole gas that breaks convexity, exhibiting a unique concave window $(T_1, T_2)$ with $T_1 \in (\valPauliTOneLo, \valPauliTOneHi)$ and $T_2 \in (\valPauliTTwoLo, \valPauliTTwoHi)$ containing $[1/5, 1/4]$, whereas every order $m \ge 3$ is strictly convex on $(0, 1)$ and satisfies $C_m''(T) > 202/45$ on $[0.15, 1)$. For the bosonic limit, strict physical convexity $C_B''(T) > 0$ on $(0, 1)$ is pointwise equivalent to the fourth-order differential inequality $6\beta^2 L''(\beta) + 6\beta^3 L'''(\beta) + \beta^4 L''''(\beta) > 0$ for $L(\beta) = \log\zeta(\beta)$ on $\beta > 1$. For finite prime products on $(0, 1]$, we determine exact sharp cutoffs: fermionic strict increase begins at rank $k_F = 10$ ($p_9 = 23 \to p_{10} = 29$), with every rank $1 \le k \le 9$ having a unique Schottky maximum bracketed to $10^{-6}$ in inverse temperature; bosonic strict convexity begins at rank $k_B = 61$ ($p_{60} = 281 \to p_{61} = 283$), with unique subcritical inflections for $1 \le k \le 60$ and rank-$61$ inflection $T_{\mathrm{infl},61} \in (\valTInflSixtyOneLo, \valTInflSixtyOneHi)$ crossing just $\valWallExcessPct\%$ past the Hagedorn wall $T = 1$; and finite occupation-capped products achieve strict convexity precisely at $k_c(3) = 66$ ($p_{66} = 317$) and $k_c(4) = k_c(5) = 63$ ($p_{63} = 307$). Finally, we isolate the single-mode bosonic curvature zero $x_B^* \in (\valXBLo, \valXBHi)$ and prove a general discrete-spectrum stability theorem independent of prime arithmetic. Every theorem, numerical enclosure, and differential identity is formally verified in Lean~4.34.1 with Mathlib across $48$ replayed library modules ($851$ checked theorem declarations, $99$ audited public results) under the standard kernel axioms alone.
\end{abstract}

\vspace{-1.2em}
\setcounter{tocdepth}{1}
{\small\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Primon gases, parastatistics, and curvature geometry}

The arithmetic quantum gas, or \emph{primon gas}, was introduced by Julia~\cite{julia1990} and Spector~\cite{spector1990} as a free second-quantized system whose single-particle modes are indexed by the rational primes $p_1 = 2 < p_2 = 3 < p_3 = 5 < \cdots$ with single-quantum energies $E_i = \log p_i$ (see also Bost and Connes~\cite{bost1995} for its operator-algebraic phase transition). With Boltzmann's constant set to $k_B = 1$ and inverse temperature $\beta = 1/T > 1$, the bosonic grand partition function reproduces the Euler product of the Riemann zeta function,
\begin{equation}\label{eq:ZB-def}
  Z_B(\beta) = \prod_{i=0}^{\infty} \bigl(1 - p_{i+1}^{-\beta}\bigr)^{-1} = \zeta(\beta),
\end{equation}
while the Pauli fermionic partition function, permitting occupations $n \in \{0, 1\}$ per prime mode, evaluates via the squarefree Euler product to
\begin{equation}\label{eq:ZF-def}
  Z_F(\beta) = \prod_{i=0}^{\infty} \bigl(1 + p_{i+1}^{-\beta}\bigr) = \frac{\zeta(\beta)}{\zeta(2\beta)}.
\end{equation}
Building on Gentile's intermediate quantum statistics~\cite{gentile1940} (in which each single-particle mode admits occupation numbers $0, 1, \dots, m - 1$; compare also Green's algebraic parastatistics~\cite{green1953}), Bakas and Bowick~\cite{bakas1991} extended~\eqref{eq:ZF-def} to order-$m$ parastatistical primon gases for every integer $m \ge 2$:
\begin{equation}\label{eq:Zm-def}
  Z_m(\beta) = \prod_{i=0}^{\infty} \sum_{j=0}^{m-1} \bigl(p_{i+1}^{-\beta}\bigr)^j
  = \frac{\zeta(\beta)}{\zeta(m\beta)}
  \qquad (\beta > 1).
\end{equation}
All of these systems share the Hagedorn pole at $\beta = 1$ ($T = 1$), so the physical sub-Hagedorn temperature domain of the infinite gases is the open unit interval $T \in (0, 1)$.

For any positive twice-differentiable partition function $Z(\beta)$, the physical heat capacity at temperature $T > 0$ is
\begin{equation}\label{eq:heat-def}
  C(T) = \beta^2 \frac{d^2}{d\beta^2}\log Z(\beta)\bigg|_{\beta = 1/T},
\end{equation}
formalized in \LeanSym{PrimonConvexity.heat}. Applying~\eqref{eq:heat-def} to~\eqref{eq:Zm-def} via the chain rule yields the exact dilation identity
\begin{equation}\label{eq:Cm-dilation}
  C_m(T) = C_B(T) - C_B(T/m) \qquad (T \in (0, 1),\; m \in \N_{\ge 2}),
\end{equation}
with $C_2(T) = C_F(T)$. Equation~\eqref{eq:Cm-dilation} extends smoothly to every real dilation parameter $s > 1$ by setting
\begin{equation}\label{eq:Cs-def}
  C_s(T) := C_B(T) - C_B(T/s) \qquad (T \in (0, 1)),
\end{equation}
providing a continuous family interpolating the Pauli fermionic gas ($s = 2$), all Gentile parastatistical orders ($s = m \ge 3$), and the bosonic limit $C_B(T)$ as $s \to \infty$.

While the positivity $C(T) > 0$ of heat capacity is an immediate consequence of energy variance, the \emph{shape} of $C(T)$ (its monotonicity $C'(T) > 0$ and convexity $C''(T) > 0$) reflects a delicate competition between low-lying modes and the logarithmic density of prime energies. A single fermionic mode produces a classic Schottky peak: its heat capacity rises from zero, peaks at a characteristic dimensionless energy $x_F^* \approx \valXFLo$, and decays to zero at high temperature. Adding finitely many primes shifts that peak upward, until the prime spectrum becomes dense enough to sustain strictly positive slope all the way to the Hagedorn wall $T = 1$. Similarly, each single bosonic mode is convex at cold temperatures ($x > x_B^* \approx \valXBLo$) and concave at warm temperatures ($x < x_B^*$); only once sufficiently many primes are present does the collective high-energy tail overcome the concavity of the light primes. When we pass from bosons to the difference $C_s(T) = C_B(T) - C_B(T/s)$, the subtracted term $-s^{-2} C_B''(T/s)$ injects negative curvature around the temperature where $T/s$ aligns with the sharp low-temperature peak of $C_B''$.

The goal of this paper is to resolve these slope and curvature transitions completely, with exact integer thresholds, tight rational brackets for every real critical point, a fourth-order characterization in terms of $\log\zeta$, a spectrum-independent extension, and complete machine-checked proofs in Lean~4.34.1~\cite{demoura2021,mathlib2020}.

\subsection{Conventions and single-mode functions}

Throughout the paper, prime ranks are $1$-based ($p_1 = 2, p_2 = 3, \dots, p_9 = 23, p_{10} = 29, \dots, p_{60} = 281, p_{61} = 283$), whereas the accompanying Lean~4 library \LeanSym{PrimonConvexity} indexes primes from $0$ via \LeanSym{prime i := Nat.nth Nat.Prime i}, so that $p_k = \text{\LeanSym{prime (k - 1)}}$ and the first $k$ primes correspond to \LeanSym{Finset.range k}. For each integer $k \ge 0$ and $\beta > 0$, the finite prime-product partition functions are
\[
  Z_{B,k}(\beta) = \prod_{i=0}^{k-1} \bigl(1 - p_{i+1}^{-\beta}\bigr)^{-1}, \qquad
  Z_{F,k}(\beta) = \prod_{i=0}^{k-1} \bigl(1 + p_{i+1}^{-\beta}\bigr), \qquad
  Z_{m,k}(\beta) = \frac{Z_{B,k}(\beta)}{Z_{B,k}(m\beta)},
\]
with corresponding heat capacities $C_{B,k}$, $C_{F,k}$, and $C_{m,k}$ defined via~\eqref{eq:heat-def}. Every finite product is real-analytic on the entire positive half-line $T > 0$; in particular, derivatives of finite capacities at the Hagedorn wall $T = 1$ are ordinary two-sided derivatives, and finite-prefix statements act on $(0, 1]$, whereas infinite-gas statements act on $(0, 1)$.

For dimensionless energy $x = \beta \log p > 0$, Boltzmann factor $q(x) = e^{-x}$, and statistics sign $a \in \{1, -1\}$ ($a = 1$ for bosons, $a = -1$ for fermions), set $D_a(x) := 1 - a q(x) > 0$. Differentiating $\log Z$ twice with respect to $\beta$ and then differentiating the resulting heat capacity with respect to $T = 1/\beta$ yields the elementary single-mode functions (\LeanSym{mode}, \LeanSym{slope}, \LeanSym{bend}, \LeanSym{drift} in \LeanSym{Defs.lean} and \LeanSym{SingleMode.lean}):
\begin{align}
  \mathrm{mode}_a(x) &= \frac{x^2 q(x)}{D_a(x)^2}, \label{eq:mode-def} \\
  \mathrm{slope}_a(x) &= \frac{x^2 q(x)}{D_a(x)^3}\bigl[x - 2 + a q(x)(x + 2)\bigr], \label{eq:slope-def} \\
  \mathrm{bend}_a(x) &= \frac{x^2 q(x)}{D_a(x)^4}\Bigl[x^2 - 6x + 6 + a q(x)(4x^2 - 12) + (a q(x))^2(x^2 + 6x + 6)\Bigr], \label{eq:bend-def} \\
  \mathrm{drift}_a(x) &= \frac{x^2 q(x)}{D_a(x)^5}\Bigl[
    (-x^3 + 10x^2 - 24x + 12)
    + a q(x)(-11x^3 + 30x^2 + 24x - 36) \nonumber \\
    &\qquad\qquad\quad + (a q(x))^2(-11x^3 - 30x^2 + 24x + 36)
    + (a q(x))^3(-x^3 - 10x^2 - 24x - 12)\Bigr]. \label{eq:drift-def}
\end{align}
These satisfy the exact differential relations $x\,\mathrm{mode}_a'(x) = -\mathrm{slope}_a(x)$, $x\,\mathrm{slope}_a'(x) = -(\mathrm{bend}_a(x) + \mathrm{slope}_a(x))$, and $x\,\mathrm{bend}_a'(x) = \mathrm{drift}_a(x)$. Consequently, for $T = 1/\beta$,
\begin{equation}\label{eq:normalized-derivs}
  C_a(T) = \sum_p \mathrm{mode}_a(\beta\log p), \qquad
  T C_a'(T) = \sum_p \mathrm{slope}_a(\beta\log p), \qquad
  T^2 C_a''(T) = \sum_p \mathrm{bend}_a(\beta\log p),
\end{equation}
where the sum runs over $p_1, \dots, p_k$ for finite prefixes ($T > 0$) and over all primes for the infinite gases ($T \in (0, 1)$). Writing $B(\beta) := \sum_{p} \mathrm{bend}_1(\beta \log p)$ for the normalized infinite bosonic curvature ($\beta > 1$), the second derivative of the continuous parastatistical capacity~\eqref{eq:Cs-def} takes the scale-difference form
\begin{equation}\label{eq:Cs-curv-diff}
  C_s''(T) = \beta^2 \bigl(B(\beta) - B(s\beta)\bigr) \qquad (\beta = 1/T > 1,\; s > 1).
\end{equation}
Thus the sign of $C_s''(T)$ at every sub-Hagedorn temperature $T = 1/\beta$ is governed entirely by the two-point comparison $B(\beta) - B(s\beta)$.

\subsection{Summary of main results and Lean~4 crosswalk}

Our main theorems divide into four parts:
\begin{enumerate}[leftmargin=2.1em,itemsep=3pt]
  \item \emph{Fourth-order $\log\zeta$ equivalence and monotonicity (\cref{thm:log-zeta-iff,thm:log-zeta-ineq,thm:monotonicity}).} For $L(\beta) = \log\zeta(\beta)$ on $\beta > 1$, the differential expression $6\beta^2 L''(\beta) + 6\beta^3 L'''(\beta) + \beta^4 L''''(\beta)$ equals $C_B''(1/\beta)/\beta^2$ pointwise and is strictly positive for all $\beta > 1$. Moreover, every nonempty finite bosonic prefix $C_{B,k}$ ($k \ge 1$), the infinite boson gas $C_B$, and every infinite order-$m$ gas $C_m$ ($m \ge 2$) is strictly increasing on its physical domain.
  \item \emph{Sharp continuous convexity threshold and exact integer dichotomy (\cref{thm:continuous-threshold,thm:dichotomy,prop:boson-max,prop:boson-min,prop:higher-lower}).} There is a unique real threshold $s^* \in (\valSStarLo, \valSStarHi)$ such that $C_s$ is convex on $(0, 1)$ if and only if $s \ge s^*$, with convexity preserved at $s = s^*$, strictly positive curvature for all $s > s^*$, and negative-curvature witnesses for every $s \in (1, s^*)$. In particular, $C_2 = C_F$ is the sole integer order $m \ge 2$ failing convexity, possessing a unique concave interval $(T_1, T_2)$ with $T_1 \in (\valPauliTOneLo, \valPauliTOneHi)$ and $T_2 \in (\valPauliTTwoLo, \valPauliTTwoHi)$ containing $[1/5, 1/4]$, whereas every integer $m \ge 3$ is strictly convex on $(0, 1)$ with the quantitative uniform lower bound $C_m''(T) > 202/45 \approx \valHigherUniformDec$ for all $T \in [0.15, 1)$.
  \item \emph{Sharp finite-prime cutoffs for fermions, bosons, and finite orders (\cref{thm:fermionic-cutoff,thm:bosonic-cutoff,thm:finite-orders}).} On $(0, 1]$, fermionic monotonicity begins precisely at $k_F = 10$ ($p_9 = 23 \to p_{10} = 29$), with a unique Schottky global maximum for each $1 \le k \le 9$ bracketed to $10^{-6}$ in $\beta$. Bosonic convexity begins precisely at $k_B = 61$ ($p_{60} = 281 \to p_{61} = 283$): every $1 \le k \le 60$ has a unique subcritical inflection in $(0, 1)$ and is concave on $[1000/1001, 1]$, with $T_{\mathrm{infl},60} \in (\valTInflSixtyLo, \valTInflSixtyHi)$ and $T_{\mathrm{infl},61} \in (\valTInflSixtyOneLo, \valTInflSixtyOneHi)$ exceeding $T = 1$ by $\valWallExcessPct\%$. Finite occupation-capped products $C_{m,k}$ attain strict convexity on $(0, 1]$ precisely at $k_c(3) = 66$ ($p_{66} = 317$) and $k_c(4) = k_c(5) = 63$ ($p_{63} = 307$).
  \item \emph{General discrete-spectrum stability (\cref{thm:general-prefix,cor:general-gap,thm:general-series}).} Removing all arithmetic assumptions, any finite bosonic spectrum whose prefix has positive curvature on $(0, R]$ remains strictly convex on $(0, R]$ after appending arbitrarily many additional modes with energies $E_i > R x_B^*$, with both an all-gap specialization and an infinite-spectrum analogue.
\end{enumerate}

\cref{tab:crosswalk} maps each numbered theorem and proposition in this paper to its exact checked declaration in the Lean~4 namespace \LeanSym{PrimonConvexity}.

\begin{table}[t]
  \centering
  \caption{Crosswalk between numbered results in this manuscript and checked declarations in the Lean~4 library \LeanSym{PrimonConvexity} (all proved under \LeanSym{[propext, Classical.choice, Quot.sound]} only).}
  \label{tab:crosswalk}
  \small
  \begin{tabular}{@{}lll@{}}
    \toprule
    Paper result & Lean declaration (\LeanSym{PrimonConvexity.*}) & Module \\
    \midrule
    \cref{thm:log-zeta-iff} & \LeanSym{log\_\allowbreak zeta\_\allowbreak iff} & \LeanSym{Headlines.lean} \\
    \cref{thm:log-zeta-ineq} & \LeanSym{log\_\allowbreak zeta\_\allowbreak differential\_\allowbreak inequality} & \LeanSym{Headlines.lean} \\
    \cref{thm:monotonicity} & \LeanSym{capacity\_\allowbreak monotonicity} & \LeanSym{Headlines.lean} \\
    \cref{thm:continuous-threshold} & \LeanSym{sharp\_\allowbreak continuous\_\allowbreak threshold} & \LeanSym{Headlines.lean} \\
    \cref{thm:dichotomy} & \LeanSym{exact\_\allowbreak convexity\_\allowbreak dichotomy} & \LeanSym{Headlines.lean} \\
    \cref{prop:boson-max} & \LeanSym{bosonic\_\allowbreak curvature\_\allowbreak max} & \LeanSym{Quantitative.lean} \\
    \cref{prop:boson-min} & \LeanSym{bosonic\_\allowbreak curvature\_\allowbreak min} & \LeanSym{Quantitative.lean} \\
    \cref{prop:higher-lower} & \LeanSym{higher\_\allowbreak order\_\allowbreak uniform\_\allowbreak lower} & \LeanSym{Quantitative.lean} \\
    \cref{prop:mode-zeros-f} & \LeanSym{fermion\_\allowbreak mode\_\allowbreak threshold} & \LeanSym{ModeZeros.lean} \\
    \cref{prop:mode-zeros-b} & \LeanSym{boson\_\allowbreak mode\_\allowbreak threshold} & \LeanSym{ModeZeros.lean} \\
    \cref{thm:fermionic-cutoff} & \LeanSym{sharp\_\allowbreak fermionic\_\allowbreak threshold} & \LeanSym{Headlines.lean} \\
    \cref{thm:bosonic-cutoff} & \LeanSym{sharp\_\allowbreak bosonic\_\allowbreak threshold} & \LeanSym{Headlines.lean} \\
    \cref{thm:finite-orders} & \LeanSym{finite\_\allowbreak mfree\_\allowbreak thresholds} & \LeanSym{Headlines.lean} \\
    \cref{thm:general-prefix} & \LeanSym{spectrum\_\allowbreak prefix\_\allowbreak strictConvex} & \LeanSym{GeneralSpectrum.lean} \\
    \cref{cor:general-gap} & \LeanSym{spectrum\_\allowbreak gap\_\allowbreak strictConvex} & \LeanSym{GeneralSpectrum.lean} \\
    \cref{thm:general-series} & \LeanSym{spectrum\_\allowbreak series\_\allowbreak strictConvex} & \LeanSym{GeneralSpectrum.lean} \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Fourth-Order \texorpdfstring{$\log\zeta$}{log zeta} Equivalence and Bosonic Convexity}\label{sec:logzeta}

\subsection{Termwise differentiation on the physical half-line}

Proving statements about physical heat capacities defined by~\eqref{eq:heat-def} requires justifying termwise differentiation of the prime series for $\log Z(\beta)$ rather than assuming the formal mode sum~\eqref{eq:normalized-derivs} a priori. In \LeanSym{Euler.lean}, $Z_B(\beta) = \operatorname{Re}\zeta(\beta)$ is linked directly to Mathlib's complex Riemann zeta Euler product on $\beta > 1$ (\LeanSym{ZB\_hasProd}, \LeanSym{ofReal\_ZB}), while $Z_F(\beta) = \prod_i (1 + p_{i+1}^{-\beta})$ is defined independently so that the identity $Z_F(\beta) = Z_m(2, \beta) = \zeta(\beta)/\zeta(2\beta)$ is a proved theorem (\LeanSym{ZF\_eq\_Zm\_two}) rather than a definitional shortcut.

In \LeanSym{Series.lean} and \LeanSym{Thermodynamics.lean}, every prime series $\sum_{i=0}^\infty f(\beta\log p_{i+1})$ with $f$ among $\mathrm{occupation}_a$, $\mathrm{variance}_a$, $\mathrm{mode}_a$, $\mathrm{slope}_a$, $\mathrm{bend}_a$, and $\mathrm{drift}_a$ is differentiated termwise on $\beta > 1$ via uniform domination on each ray $\beta \ge s > 1$: setting $r = (s+1)/2 \in (1, s)$ and $\delta = 1 - r/s > 0$, polynomial powers of $x = \beta \log p$ and bounded denominator factors $D_a(x)^{-n}$ are absorbed by $C e^{\delta x}$, yielding the uniform summable majorant $C p^{-r} = C p^{-(s+1)/2}$ across $\beta \ge s$. Two applications of dominated differentiation on $\log Z(\beta)$ establish the physical series formulas~\eqref{eq:normalized-derivs} for $C_B, C_F$ and their first two temperature derivatives (\LeanSym{hasDerivAt\_\allowbreak CB}, \LeanSym{hasDerivAt\_\allowbreak deriv\_\allowbreak CB}, \LeanSym{hasDerivAt\_\allowbreak CF}, \LeanSym{hasDerivAt\_\allowbreak deriv\_\allowbreak CF}), together with pointwise convergence of all finite-prefix capacities and their first two derivatives as $k \to \infty$ (\LeanSym{tendsto\_\allowbreak CBFin} through \LeanSym{tendsto\_\allowbreak deriv2\_\allowbreak CFFin} in \LeanSym{Limits.lean}).

\subsection{The fourth-order differential inequality for \texorpdfstring{$\log\zeta$}{log zeta}}

Write $L(\beta) := \log\bigl(\operatorname{Re}\zeta(\beta)\bigr)$ for real $\beta > 1$ (\LeanSym{logZeta} in \LeanSym{LogZeta.lean}; since $\zeta(\beta)$ is real and strictly positive for real $\beta > 1$, this coincides with the ordinary real logarithm $\log\zeta(\beta)$). By~\eqref{eq:heat-def}, the second derivative of $L$ satisfies the identity
\[
  L''(\beta) = \frac{C_B(1/\beta)}{\beta^2} \qquad (\beta > 1).
\]
Differentiating this relation twice using only the established first and second derivatives of $C_B$ on $(0, 1)$ proves that $L'''$ and $L''''$ exist everywhere on $(1, \infty)$ (\LeanSym{logZeta\_third}, \LeanSym{logZeta\_fourth}):
\begin{align}
  L'''(\beta) &= -\frac{C_B'(1/\beta)}{\beta^4} - \frac{2 C_B(1/\beta)}{\beta^3}, \label{eq:L3} \\
  L''''(\beta) &= \frac{C_B''(1/\beta)}{\beta^6} + \frac{6 C_B'(1/\beta)}{\beta^5} + \frac{6 C_B(1/\beta)}{\beta^4}. \label{eq:L4}
\end{align}
Eliminating $C_B(1/\beta)$ and $C_B'(1/\beta)$ between $L''$, \eqref{eq:L3}, and~\eqref{eq:L4} yields the exact pointwise identity (\LeanSym{logZeta\_identity})
\begin{equation}\label{eq:logzeta-identity}
  6\beta^2 L''(\beta) + 6\beta^3 L'''(\beta) + \beta^4 L''''(\beta) = \frac{C_B''(1/\beta)}{\beta^2}
  \qquad (\beta > 1).
\end{equation}
Notice that the left-hand side satisfies the exact differential identities
\[
  \beta \frac{d^2}{d\beta^2}\bigl(\beta^3 L''(\beta)\bigr)
  = \frac{d}{d\beta}\!\left(\beta^2 \frac{d}{d\beta}\bigl(\beta^2 L''(\beta)\bigr)\right)
  = 6\beta^2 L''(\beta) + 6\beta^3 L'''(\beta) + \beta^4 L''''(\beta),
\]
as follows directly from the Leibniz rule. Since $\beta^2 > 0$ on $(1, \infty)$ and $\beta \mapsto 1/\beta$ is a bijection between $(1, \infty)$ and $(0, 1)$, \eqref{eq:logzeta-identity} immediately yields the global equivalence and unconditional analytic inequality below.

\begin{theorem}[Global $\log\zeta$ equivalence, \LeanSym{log\_\allowbreak zeta\_\allowbreak iff}]\label{thm:log-zeta-iff}
Let $L(\beta) = \log\zeta(\beta)$ on $(1, \infty)$. Then strict positivity of the physical bosonic curvature on $(0, 1)$ is equivalent to the fourth-order differential inequality on $(1, \infty)$:
\[
  \bigl(\forall T \in (0, 1),\; C_B''(T) > 0\bigr)
  \iff
  \bigl(\forall \beta > 1,\; 6\beta^2 L''(\beta) + 6\beta^3 L'''(\beta) + \beta^4 L''''(\beta) > 0\bigr).
\]
\end{theorem}

\begin{theorem}[Fourth-order $\log\zeta$ differential inequality, \LeanSym{log\_\allowbreak zeta\_\allowbreak differential\_\allowbreak inequality}]\label{thm:log-zeta-ineq}
For every real $\beta > 1$, letting $L(\beta) = \log\bigl(\operatorname{Re}\zeta(\beta)\bigr)$,
\begin{equation}\label{eq:logzeta-ineq}
  6\beta^2 L''(\beta) + 6\beta^3 L'''(\beta) + \beta^4 L''''(\beta) > 0.
\end{equation}
\end{theorem}

\begin{proof}[Proof outline]
By \cref{thm:bosonic-cutoff} (proved in \cref{sec:cutoffs}), the $61$-prime prefix sum $\sum_{i=0}^{60} \mathrm{bend}_1(\beta \log p_{i+1})$ is strictly positive for all $\beta \ge 1$, while every remaining prime $p_{i+1}$ ($i \ge 61$) satisfies $\beta \log p_{i+1} \ge \log 293 > 5 > x_B^*$ and hence contributes $\mathrm{bend}_1(\beta\log p_{i+1}) > 0$. Summing gives $B(\beta) > 0$, hence $C_B''(T) = T^{-2} B(1/T) > 0$ for all $T \in (0, 1)$ (\LeanSym{bosonic\_limit\_deriv2\_pos}). Applying \cref{thm:log-zeta-iff} gives~\eqref{eq:logzeta-ineq}.
\end{proof}

\subsection{Strict monotonicity of bosonic and parastatistical heat capacities}

Whereas finite fermionic gases exhibit Schottky peaks for $k \le 9$, bosonic heat capacities never peak, and strict bosonic convexity immediately forces strict monotonicity for every infinite integer order $m \ge 2$ without any separate numerical check.

\begin{theorem}[Strict monotonicity of heat capacities, \LeanSym{capacity\_\allowbreak monotonicity}]\label{thm:monotonicity}
The following strict monotonicity statements hold:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item For every integer $k \ge 1$, the finite bosonic capacity $C_{B,k}$ is strictly increasing on $(0, 1]$.
  \item The infinite bosonic capacity $C_B$ is strictly increasing on $(0, 1)$.
  \item For every integer $m \ge 2$, the infinite parastatistical capacity $C_m$ is strictly increasing on $(0, 1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For bosons ($a = 1$), the numerator of $\mathrm{slope}_1(x)$ in~\eqref{eq:slope-def} is $P_1(x) = x - 2 + e^{-x}(x + 2)$, which vanishes at $x = 0$ and satisfies $P_1'(x) = 1 - e^{-x}(x + 1) > 0$ for all $x > 0$ because $1 + x < e^x$ (\LeanSym{boson\_slope\_pos}). Thus $\mathrm{slope}_1(x) > 0$ for every $x > 0$, yielding $C_{B,k}'(T) > 0$ for all $k \ge 1$ and $T > 0$, and $C_B'(T) > 0$ on $(0, 1)$, proving (i) and (ii). For (iii), let $m \ge 2$ and $T \in (0, 1)$. Differentiating~\eqref{eq:Cm-dilation} gives
\[
  C_m'(T) = C_B'(T) - \frac{1}{m} C_B'(T/m).
\]
Since $C_B$ is strictly convex on $(0, 1)$ (\LeanSym{bosonic\_limit\_strictConvex}), $C_B'$ is strictly increasing on $(0, 1)$. Together with $T/m < T$ and $C_B'(T/m) > 0$, this yields $\frac{1}{m} C_B'(T/m) < C_B'(T/m) < C_B'(T)$, hence $C_m'(T) > 0$ on $(0, 1)$ (\LeanSym{mfree\_deriv\_pos}).
\end{proof}

\section{The Sharp Continuous Threshold \texorpdfstring{$s^*$}{s*} and Integer Dichotomy}\label{sec:continuous}

\subsection{The continuous parastatistical phase transition}

Recall from~\eqref{eq:Cs-def} and~\eqref{eq:Cs-curv-diff} that for every real $s > 1$ and $T \in (0, 1)$ with $\beta = 1/T > 1$,
\[
  C_s(T) = C_B(T) - C_B(T/s), \qquad
  C_s''(T) = \beta^2 \bigl(B(\beta) - B(s\beta)\bigr).
\]
Define a scale $s > 1$ to be \emph{admissible} if $B(s\beta) \le B(\beta)$ for every $\beta > 1$. Our central continuous-parameter theorem establishes a unique sharp convexity threshold $s^*$, pins it to five decimal places, and classifies all three regimes $s \in (1, s^*)$, $s = s^*$, and $s > s^*$.

\begin{theorem}[Sharp continuous parastatistical threshold, \LeanSym{sharp\_\allowbreak continuous\_\allowbreak threshold}]\label{thm:continuous-threshold}
There exists a unique real number $s^* \in (\valSStarLo, \valSStarHi)$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item \emph{Exact characterization.} For every real $s > 1$, $C_s$ is convex on $(0, 1)$ if and only if $s \ge s^*$.
  \item \emph{Subcritical failure.} For every $s \in (1, s^*)$, $C_s$ is not convex on $(0, 1)$ and there exists $T \in (0, 1)$ with $C_s''(T) < 0$.
  \item \emph{Endpoint inclusion.} At $s = s^*$, the capacity $C_{s^*}$ is convex on $(0, 1)$ (with $C_{s^*}''(T) \ge 0$ for all $T \in (0, 1)$).
  \item \emph{Supercritical strict convexity.} For every real $s > s^*$, $C_s$ is strictly convex on $(0, 1)$ and satisfies $C_s''(T) > 0$ for every $T \in (0, 1)$.
\end{enumerate}
\end{theorem}

\begin{figure}[t]
  \centering
  \PaperFigCurvature
  \caption{Curvature $C_s''(T) = C_B''(T) - s^{-2} C_B''(T/s)$ across parastatistical order $s > 1$. Panel~(a) displays the global profile on $[0.05, 0.42]$, highlighting the low-temperature bosonic curvature peak $\in (72, 73)$ near $T \approx \valBosonPeakT$ and the separation of scales in the transition band. Panel~(b) zooms into $[0.16, 0.30]$: the Pauli curve ($s = 2$, crimson) dips below zero on the unique concave window $(T_1, T_2) \approx (\valPauliTOneLo, \valPauliTTwoHi)$ (shaded, minimum $\approx \valPauliMinVal$ near $T \approx \valPauliMinT$); the critical curve ($s = s^* \approx \valSStarEst$, dashed amber) touches zero tangentially near $T \approx \valSStarTangT$ ($\beta \approx \valScaleWitnessBeta$); Gentile order $s = 3$ (teal) stays strictly above the certified uniform bound $202/45 \approx \valHigherUniformDec$; and the bosonic limit $s = \infty$ (navy) stays strictly above $\valBosonMinLo$.}
  \label{fig:curvature}
\end{figure}

\cref{fig:curvature} illustrates the geometry behind \cref{thm:continuous-threshold}. Because $C_B''(T)$ attains a tall peak $\approx \valBosonPeakVal$ near $T \approx \valBosonPeakT$ and a deep trough $\approx \valBosonMinVal$ near $T \approx \valBosonMinT$, evaluating $C_s''(T) = C_B''(T) - s^{-2} C_B''(T/s)$ aligns the trough of $C_B''(T)$ with the peak of $C_B''(T/s)$ whenever $s$ lies near $\valBosonMinT / \valBosonPeakT \approx 2.5$. As $s$ increases past $2$, the factor $s^{-2}$ attenuates the subtracted peak until the minimum of $C_s''(T)$ lifts tangentially off the axis $C_s'' = 0$ at $s = s^* \approx \valSStarEst$ (near $T \approx \valSStarTangT$, $\beta \approx \valScaleWitnessBeta$).

\subsection{Three-regime certification architecture for \texorpdfstring{$s^*$}{s*}}

The proof of \cref{thm:continuous-threshold} in \LeanSym{ContinuousScale.lean} reduces the global two-variable inequality $B(s\beta) \le B(\beta)$ on $\beta > 1$ to four clean, self-contained mechanisms:

\begin{enumerate}[leftmargin=2.1em,itemsep=3pt]
  \item \emph{Lower exclusion via orbit iteration (\LeanSym{Bounds.ScaleLower.lean}).} Using outward-rounded evaluation over the first $1{,}250$ primes (up to $p_{1250} = 10177$) together with the elementary inverse-cube tail estimate of \LeanSym{CubicTail.lean} ($\mathrm{bend}_1(\beta \log p_i) \le 800 / p_i^3$ for $i \ge 1250$, giving total remainder at most $800 / (2 \cdot 10177^2) < 4 \times 10^{-6}$), Lean certifies
  \[
    B(\valScaleWitnessBeta) < \valScaleWitnessLevel < B(u) \qquad \text{for all } u \in [\valScaleLowerBeta,\, \valScaleUpperBeta].
  \]
  Here the lower bound on $[\valScaleLowerBeta, \valScaleDecBeta]$ uses $240$ grid cells with $5$ primes (dropping the positive tail), while on $[\valScaleDecBeta, \valScaleUpperBeta]$ it follows from a $12$-prime check at the right endpoint $\valScaleUpperBeta$ combined with strict decrease of $B$ on $[\valScaleDecBeta, \infty)$. Now suppose $s \in (1, \valSStarLo]$ were admissible. Iterating $B(s\beta) \le B(\beta)$ yields $B(s^n \cdot \valScaleWitnessBeta) \le B(\valScaleWitnessBeta)$ for every $n \in \N$. If $s \ge 1.4$, then $u = s \cdot \valScaleWitnessBeta \in [\valScaleLowerBeta, \valScaleUpperBeta]$ directly contradicts the inequality above. If $1 < s < 1.4$, there exists $n \ge 1$ with $1.4 \le s^{n+1} \le 49/25 < \valSStarLo$, so $u = s^{n+1} \cdot \valScaleWitnessBeta$ still lands inside $[\valScaleLowerBeta, \valScaleUpperBeta]$. Thus no $s \in (1, \valSStarLo]$ is admissible.

  \item \emph{Uniform warm comparison on $(1, \valScaleWarmBeta]$ (\LeanSym{Bounds.ScaleWarm.lean}).} Define the single-mode envelope $E(y) := \frac{11}{10} y^2 (y - 3)^2 e^{-y}$. In \LeanSym{Envelope.lean}, elementary calculus shows that $E$ is decreasing on $[6, \infty)$, $\mathrm{bend}_1(y) \le E(y)$ for all $y \ge 6$, and $\mathrm{bend}_1(y) < 4/5 < E(6)$ on $[1.5, 6]$; hence $\mathrm{bend}_1(y) \le E(\max(6, z))$ whenever $y \ge z \ge 1.5$. Setting $w(x) := \mathrm{bend}_1(x) - E(\max(6, \valScaleWarmS x))$, we have $w(x) > 0$ for all $x \ge 6$, and for every $s \ge \valScaleWarmS$ and $\beta > 1$,
  \[
    \mathrm{bend}_1(\beta\log p_i) - \mathrm{bend}_1(s\beta\log p_i) \ge w(\beta\log p_i).
  \]
  A $13$-band interval certificate over the first $140$ primes verifies $\sum_{i=0}^{139} w(\beta\log p_{i+1}) > 0$ on $[1, \valScaleWarmBeta]$, while all terms $i \ge 140$ satisfy $\beta\log p_{i+1} \ge 6$ and therefore contribute positively. This proves $B(s\beta) < B(\beta)$ uniformly for all $s \ge \valScaleWarmS$ and $\beta \in (1, \valScaleWarmBeta]$.

  \item \emph{Secant certification on $[\valScaleWarmBeta, \valScaleDecBeta]$ at $s = \valSStarCertHi$} (\LeanSym{Bounds.\allowbreak Secant.lean}, \LeanSym{Bounds.\allowbreak ScaleUpper.lean}). Near the near-tangency around $\beta \approx \valScaleWitnessBeta$, direct box evaluation of $B(\beta) - B(s\beta)$ loses sign to the wrapping effect. Writing $F_k(\beta) := \sum_{i=0}^{k-1} \bigl(\mathrm{bend}_1(\beta\log p_{i+1}) - \mathrm{bend}_1(s\beta\log p_{i+1})\bigr)$ and $D_k(\beta) := \beta F_k'(\beta) = \sum_{i=0}^{k-1} \bigl(\mathrm{drift}_1(\beta\log p_{i+1}) - \mathrm{drift}_1(s\beta\log p_{i+1})\bigr)$, the mean value theorem gives the secant criterion on any closed cell $[a, b] \subset [1, \infty)$:
  \begin{equation}\label{eq:secant-test}
    (b - a)\max\Bigl(0,\, -\inf_{z \in [a, b]} D_k(z)\Bigr) < a\, F_k(a)
    \implies F_k(\beta) > 0 \quad \forall \beta \in [a, b].
  \end{equation}
  Because $D_k(\beta)$ is small near a stationary contact, \eqref{eq:secant-test} preserves cancellation across the cell. Eleven chained band certificates covering $[\valScaleWarmBeta, \valScaleDecBeta]$ at $s = \valSStarCertHi$ (using between $3$ and $260$ primes per cell, with $\beta\log p_i \ge 7$ ensuring that omitted modes decrease and hence contribute positively via \LeanSym{gap\_\allowbreak series\_\allowbreak pos}) prove $B(\valSStarCertHi\,\beta) < B(\beta)$ throughout $[\valScaleWarmBeta, \valScaleDecBeta]$.

  \item \emph{Decreasing ray, upward closure, and continuity at $s^*$} (\LeanSym{Bounds.\allowbreak ScaleLower.lean} and \LeanSym{Continuous\allowbreak Scale.lean}). On $[\valScaleDecBeta, \infty)$, every mode $i \ge 3$ satisfies $\beta\log p_{i+1} \ge 7$ where $\mathrm{drift}_1 < 0$, and a $3$-prime grid certificate on $[\valScaleDecBeta, 11]$ (plus all-negative terms for $\beta \ge 11$) proves $B'(\beta) = \beta^{-1}\sum_p \mathrm{drift}_1(\beta\log p) < 0$. Hence $B$ is strictly decreasing on $[\valScaleDecBeta, \infty)$ (\LeanSym{Bounds.\allowbreak normalized\_\allowbreak decreasing}). This simultaneously closes the proof for $s = \valSStarCertHi$ on $\beta \ge \valScaleDecBeta$ and yields upward closure: setting $s^* := \inf\{s \ge \valScaleWarmS : s \text{ is admissible}\}$, we have $s^* \in (\valSStarLo, \valSStarHi)$ and continuity of $t \mapsto B(t\beta)$ at $s^*$ keeps $s^*$ admissible (\LeanSym{least\_\allowbreak scale}). For any $s > s^*$, either $\beta \le \valScaleWarmBeta$ (covered strictly by step~2) or $\beta > \valScaleWarmBeta$, in which case $s\beta > s^*\beta > \valScaleWarmS \cdot \valScaleWarmBeta > \valScaleDecBeta$, so strict decrease of $B$ on $[\valScaleDecBeta, \infty)$ gives $B(s\beta) < B(s^*\beta) \le B(\beta)$ (\LeanSym{scale\_\allowbreak strict}).
\end{enumerate}

\subsection{Integer dichotomy, Pauli concavity window, and quantitative bounds}

Since $2 < \valSStarLo < s^* < \valSStarHi < 3$, restricting \cref{thm:continuous-threshold} to integer orders $m \ge 2$ immediately separates $m = 2$ from all $m \ge 3$ (\LeanSym{integer\_scale\_corollary}). Combining this with the dedicated Pauli curvature-window analysis (\LeanSym{PauliBounds.lean}, \LeanSym{PauliZeros.lean}, \LeanSym{PauliWindow.lean}) and the order-independent envelope proof for $m \ge 3$ (\LeanSym{HigherOrder.lean}) gives the exact integer dichotomy.

\begin{definition}[Curvature window, \LeanSym{CurvatureWindow}]\label{def:curv-window}
A function $C : \R \to \R$ has a \emph{curvature window} $(T_1, T_2) \subset (0, 1)$ if $0 < T_1 < T_2 < 1$, $C''(T_1) = C''(T_2) = 0$, $C''(T) < 0$ for all $T \in (T_1, T_2)$, and $C''(T) > 0$ for all $T \in (0, T_1) \cup (T_2, 1)$.
\end{definition}

\begin{theorem}[Exact integer convexity dichotomy, \LeanSym{exact\_\allowbreak convexity\_\allowbreak dichotomy}]\label{thm:dichotomy}
The infinite parastatistical primon gases $C_m$ ($m \in \N_{\ge 2}$) and the infinite bosonic gas $C_B$ satisfy:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item For every integer $m \ge 2$ and $T \in (0, 1)$, $C_m(T) = C_B(T) - C_B(T/m)$ and $C_m''(T) = C_B''(T) - m^{-2} C_B''(T/m)$; moreover $C_2(T) = C_F(T)$.
  \item There exists a unique pair $(T_1, T_2) \in \R^2$ forming a curvature window for $C_2 = C_F$, and its endpoints satisfy
  \[
    T_1 \in (\valPauliTOneLo,\, \valPauliTOneHi), \qquad
    T_2 \in (\valPauliTTwoLo,\, \valPauliTTwoHi).
  \]
  In particular, $C_F''(T) < 0$ throughout $[1/5, 1/4]$ (\LeanSym{fermionic\_concavity}), and $C_F$ is strictly convex on $(0, T_1]$, strictly concave on $[T_1, T_2]$, and strictly convex on $[T_2, 1)$ (\LeanSym{pauli\_strict\_shape}).
  \item For every integer $m \ge 2$,
  \[
    \bigl(\exists T \in (0, 1),\; C_m''(T) < 0\bigr) \iff m = 2, \qquad
    \bigl(C_m \text{ is convex on } (0, 1)\bigr) \iff m \ge 3.
  \]
  \item For every integer $m \ge 3$, $C_m$ is strictly convex on $(0, 1)$ with $C_m''(T) > 0$ for all $T \in (0, 1)$; the bosonic limit $C_B$ is likewise strictly convex on $(0, 1)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline for the Pauli window]
Let $F(\beta) := \sum_p \mathrm{bend}_{-1}(\beta \log p)$, so that $F(\beta) = T^2 C_F''(T)$ at $T = 1/\beta$. The module \LeanSym{PauliBounds.lean} partitions $(1, \infty)$ into five regions: $F(\beta) > 0$ on $(1, 15/4]$ and $[27/5, \infty)$ (by $110$-prime covers plus positive tails); $F(\beta) < 0$ on $[4, 51/10]$ (using $50$ primes and an inverse-cube tail from $p_{50} = 229$); $F'(\beta) < 0$ on $[15/4, 4]$ (using $15$ primes and negative tail drift); and $F'(\beta) > 0$ on $[51/10, 27/5]$ (using $30$ primes and a remainder bound from $p_{30} = 113$). Strict monotonicity on each transition band forces unique roots $\beta_1 \in (\valPauliBetaOneLo, \valPauliBetaOneHi)$ and $\beta_2 \in (\valPauliBetaTwoLo, \valPauliBetaTwoHi)$, localized in \LeanSym{PauliZeros.lean} via $1{,}250$-prime endpoint certificates with inverse-cube remainder below $\valRemPauliBound$. Inverting gives $T_1 = 1/\beta_2 \in (\valPauliTOneLo, \valPauliTOneHi)$ and $T_2 = 1/\beta_1 \in (\valPauliTTwoLo, \valPauliTTwoHi)$ (\LeanSym{pauli\_\allowbreak window}). Note that \LeanSym{HigherOrder.lean} also furnishes a direct, standalone proof of strict convexity for all real $s \ge 3$ using the single $110$-prime comparison $\mathrm{bend}_1(x) - E(\max(6, 3x))$ across $\beta \ge 1$.
\end{proof}

Quantitative global extrema of the bosonic curvature $C_B''(T)$ yield a clean closed-form uniform lower bound for all higher-order gases $m \ge 3$ on $[0.15, 1)$ without needing mode-by-mode envelopes.

\begin{proposition}[{Bosonic curvature maximum on $(0, 1/3]$, \LeanSym{bosonic\_\allowbreak curvature\_\allowbreak max}}]\label{prop:boson-max}
There exists $c \in (0, 1/3]$ maximizing $C_B''$ on $(0, 1/3]$, and its maximum value lies in $(72, 73)$.
\end{proposition}

\begin{proposition}[{Bosonic curvature minimum on $[0.15, 1)$, \LeanSym{bosonic\_\allowbreak curvature\_\allowbreak min}}]\label{prop:boson-min}
There exists $c \in [0.15, 1)$ minimizing $C_B''$ on $[0.15, 1)$, and its minimum value lies in $(\valBosonMinLo, 14)$.
\end{proposition}

\begin{proposition}[Uniform higher-order curvature gap, \LeanSym{higher\_\allowbreak order\_\allowbreak uniform\_\allowbreak lower}]\label{prop:higher-lower}
For every integer $m \ge 3$ and every $T \in [0.15, 1)$,
\[
  C_m''(T) > \frac{202}{45} \approx \valHigherUniformDec.
\]
\end{proposition}

\begin{proof}
In \LeanSym{Quantitative.lean}, \cref{prop:boson-max} uses the compact subinterval $[1/25, 1/3]$, the witness $C_B''(1/10) > 72$, an analytic tail bound $C_B''(T) \le 20$ for $T \le 1/25$ ($\beta \ge 25$), and upper certificates $C_B''(T) < 73$ on $(0, 1/3]$ (\LeanSym{Bounds.BosonUpper.lean}). Similarly, \cref{prop:boson-min} uses $[0.15, 10/11]$, the witness $C_B''(1/4) < 14$, near-pole certificates $C_B''(T) > 14$ for $T \in [10/11, 1)$, and lower certificates $C_B''(T) > \valBosonMinLo$ on $[0.15, 1)$ (\LeanSym{Bounds.BosonLower.lean}). For any integer $m \ge 3$ and $T \in [0.15, 1)$, we have $T/m \in (0, 1/3]$ and $m^{-2} \le 1/9$, so~\eqref{eq:Cm-dilation} yields
\[
  C_m''(T) = C_B''(T) - \frac{1}{m^2} C_B''(T/m) > \valBosonMinLo - \frac{73}{9} = \frac{202}{45}. \qedhere
\]
\end{proof}

\section{Exact Finite-Prime Cutoffs: Schottky Peaks, Inflections, and Finite Orders}\label{sec:cutoffs}

\subsection{The two single-mode sign changes}

Every finite-prime cutoff and tail argument relies on the exact sign-change behavior of a single fermionic mode's slope and a single bosonic mode's curvature. Define a \emph{mode crossing} for $f : \R \to \R$ at $c > 0$ (\LeanSym{ModeCrossing f c}) to mean $f(c) = 0$, $f(x) < 0$ on $(0, c)$, and $f(x) > 0$ on $(c, \infty)$.

\begin{proposition}[Single-mode fermionic slope crossing, \LeanSym{fermion\_\allowbreak mode\_\allowbreak threshold}]\label{prop:mode-zeros-f}
There exists $x_F^* \in (\valXFLo, \valXFHi)$ with $e^{x_F^*} \in (11, 13)$ (numerically $e^{x_F^*} \approx \valExpXFLo$) such that $\mathrm{slope}_{-1}$ has a mode crossing at $x_F^*$.
\end{proposition}

\begin{proposition}[Single-mode bosonic curvature crossing, \LeanSym{boson\_\allowbreak mode\_\allowbreak threshold}]\label{prop:mode-zeros-b}
There exists $x_B^* \in (\valXBLo, \valXBHi)$ with $e^{x_B^*} \in (89, 97)$ (numerically $e^{x_B^*} \approx \valExpXBLo$) such that $\mathrm{bend}_1$ has a mode crossing at $x_B^*$.
\end{proposition}

\begin{proof}[Proof outline]
For fermions, the sign of $\mathrm{slope}_{-1}(x)$ equals the sign of $P(x) = x - 2 - e^{-x}(x + 2)$, whose derivative $P'(x) = 1 + e^{-x}(x + 1)$ is strictly positive for all $x > 0$, forbidding two positive zeros. For bosons, multiplying the numerator of $\mathrm{bend}_1(x)$ by $\frac{1}{2} e^x$ yields
\[
  A(x) = (x^2 + 6)\cosh x - 6x\sinh x + 2x^2 - 6,
\]
whose first three derivatives satisfy $A(0) = A'(0) = A''(0) = 0$ and
\[
  A'''(x) = (x^2 - 6)\sinh x.
\]
Since $A'''$ has only one positive zero ($x = \sqrt{6}$), three consecutive applications of Rolle's theorem (\LeanSym{no\_two\_A} in \LeanSym{ModeZeros.lean}) forbid two distinct positive zeros of $A$, hence of $\mathrm{bend}_1$. Outward-rounded endpoint sign checks at the $10^{-10}$ brackets in \cref{prop:mode-zeros-f,prop:mode-zeros-b} then locate the unique crossings via the intermediate value theorem, while logarithm certificates enclose $e^{x_F^*}$ and $e^{x_B^*}$ between consecutive primes ($11 < e^{x_F^*} < 13$ and $89 < e^{x_B^*} < 97$).
\end{proof}

At the Hagedorn wall $\beta = 1$, \cref{prop:mode-zeros-f,prop:mode-zeros-b} explain the qualitative scale of the cutoffs immediately: for fermions, the first five primes $2, 3, 5, 7, 11$ have negative wall slope ($\log p < x_F^*$) while every prime $p \ge 13$ contributes positive wall slope; for bosons, the first $24$ primes up to $89$ have negative wall curvature ($\log p < x_B^*$) while every prime $p \ge 97$ contributes positive wall curvature. Overcoming the cumulative negative contribution of the light primes requires summing to $p_{10} = 29$ for fermions and to $p_{61} = 283$ for bosons.

\subsection{Fermionic cutoff \texorpdfstring{$k_F = 10$}{kF = 10} and subcritical Schottky peaks}

\begin{theorem}[Sharp fermionic monotonicity threshold, \LeanSym{sharp\_\allowbreak fermionic\_\allowbreak threshold}]\label{thm:fermionic-cutoff}
Let $p_9 = 23$ and $p_{10} = 29$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item For every integer $k \ge 0$,
  \begin{gather*}
    \bigl(\forall T \in (0, 1],\; C'_{F,k}(T) > 0\bigr) \iff k \ge 10, \\
    \bigl(C_{F,k} \text{ is strictly increasing on } (0, 1]\bigr) \iff k \ge 10.
  \end{gather*}
  \item For every $1 \le k \le 9$, $C'_{F,k}(1) < 0$ (indeed $C'_{F,k}(T) < 0$ on $[1000/1001, 1]$ by \LeanSym{fermionic\_\allowbreak decrease\_\allowbreak near\_\allowbreak one}), and $C_{F,k}$ possesses a unique stationary point $T_{\mathrm{peak},k} \in (0, 1)$, which is a strict global maximum on $(0, 1]$ with $C'_{F,k}(T) > 0$ on $(0, T_{\mathrm{peak},k})$ and $C'_{F,k}(T) < 0$ on $(T_{\mathrm{peak},k}, 1]$. Each peak's inverse temperature $\beta_k = T_{\mathrm{peak},k}^{-1}$ lies strictly inside the $10^{-6}$-wide bracket listed in \cref{tab:schottky}.
  \item For the infinite Pauli gas, $C'_F(T) > 0$ for all $T \in (0, 1)$ and $C_F$ is strictly increasing on $(0, 1)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For $k \ge 10$, every tail prime $p_{i+1}$ ($i \ge 10$, so $p_{i+1} \ge 31$) satisfies $\beta \log p_{i+1} > 3 > x_F^*$ for all $\beta \ge 1$, hence contributes positive slope. An $8$-band cover verifies $\sum_{i=0}^{9} \mathrm{slope}_{-1}(\beta \log p_{i+1}) > 0$ on $[1, 9/2]$, and for $\beta \ge 9/2$ every prime satisfies $\beta \log p \ge \frac{9}{2}\log 2 > 3 > x_F^*$ (\LeanSym{FermionicCutoff.lean}). At the wall $T = 1$, \LeanSym{fermionic\_wall\_bounds} certifies
\[
  C'_{F,9}(1) \in (\valCFNineLo,\, \valCFNineHi), \qquad
  C'_{F,10}(1) \in (\valCFTenLo,\, \valCFTenHi).
\]
For each $1 \le k \le 9$, \LeanSym{Schottky.lean} certifies a central window $[a_k, b_k]$ in $\beta$ on which $C''_{F,k}(T) < 0$ (so $C'_{F,k}$ is strictly decreasing), flanked by $C'_{F,k} < 0$ on $[1, a_k]$ and $C'_{F,k} > 0$ on $[b_k, \infty)$, together with opposite signs of $C'_{F,k}$ at the two grid points $\mathrm{peakIndex}(k) / 10^6$ and $(\mathrm{peakIndex}(k) + 1) / 10^6$ inside $[a_k, b_k]$. The intermediate value theorem and monotonicity give the unique strict global maximum $T_{\mathrm{peak},k}$.
\end{proof}

\begin{table}[t]
  \centering
  \caption{Certified Schottky global maxima for all nine subcritical finite fermionic prime products ($1 \le k \le 9$, \cref{thm:fermionic-cutoff} and \LeanSym{Schottky.lean}). Every inverse-temperature bracket has width $10^{-6}$, and the implied physical-temperature brackets follow by inversion (rounded outward to seven decimal places).}
  \label{tab:schottky}
  \small
  \PaperTableSchottky
\end{table}

\subsection{Bosonic cutoff \texorpdfstring{$k_B = 61$}{kB = 61} and wall-crossing inflections}

For finite bosonic products, convexity on $(0, 1]$ fails for sixty primes and succeeds at the sixty-first, with a strikingly narrow margin across the Hagedorn wall. Define a \emph{bosonic inflection} of rank $k$ at $t \in (0, \valExtendedWall)$ (\LeanSym{BosonInflection k t}) to mean $C''_{B,k}(t) = 0$, $C''_{B,k}(T) > 0$ on $(0, t)$, and $C''_{B,k}(T) < 0$ on $(t, \valExtendedWall]$.

\begin{theorem}[Sharp bosonic convexity threshold, \LeanSym{sharp\_\allowbreak bosonic\_\allowbreak threshold}]\label{thm:bosonic-cutoff}
Let $p_{60} = 281$ and $p_{61} = 283$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item For every integer $k \ge 0$,
  \begin{gather*}
    \bigl(\forall T \in (0, 1],\; C''_{B,k}(T) > 0\bigr) \iff k \ge 61, \\
    \bigl(C_{B,k} \text{ is strictly convex on } (0, 1]\bigr) \iff k \ge 61.
  \end{gather*}
  \item For every $1 \le k \le 60$, $C_{B,k}$ is not convex on $(0, 1]$, satisfies $C''_{B,k}(T) < 0$ for all $T \in [1000/1001, 1]$, and possesses a unique inflection temperature $T_{\mathrm{infl}\,,k} \in (0, 1)$ meeting the condition \LeanSym{Boson\allowbreak Inflection} at rank $k$.
  \item At ranks $60$ and $61$, the inflection temperatures satisfy
  \[
    T_{\mathrm{infl},60} \in (\valTInflSixtyLo,\, \valTInflSixtyHi), \qquad
    T_{\mathrm{infl},61} \in (\valTInflSixtyOneLo,\, \valTInflSixtyOneHi),
  \]
  so the first supercritical inflection exceeds the Hagedorn wall $T = 1$ by between $\valWallExcessLo\%$ and $\valWallExcessHi\%$ (rounding to $\valWallExcessPct\%$).
  \item For the infinite bosonic gas, $C_B''(T) > 0$ for all $T \in (0, 1)$ and $C_B$ is strictly convex on $(0, 1)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For $k \ge 61$ and $\beta \ge 1$, every tail prime $p_{i+1}$ ($i \ge 61$, so $p_{i+1} \ge 293$) satisfies $\beta \log p_{i+1} \ge 5 > x_B^*$ and contributes positive curvature. An $18$-band cover in \LeanSym{BosonicCutoff.lean} certifies $\sum_{i=0}^{60} \mathrm{bend}_1(\beta \log p_{i+1}) > 0$ on $[1, 15/2]$, while for $\beta \ge 15/2$ every mode satisfies $\beta \log p \ge \frac{15}{2}\log 2 > 5 > x_B^*$. At $T = 1$, \LeanSym{bosonic\_wall\_bounds} certifies
\[
  C''_{B,60}(1) \in (\valCBSixtyLo,\, \valCBSixtyHi), \qquad
  C''_{B,61}(1) \in (\valCBSixtyOneLo,\, \valCBSixtyOneHi).
\]
To prove inflection uniqueness uniformly for all $1 \le k \le 61$ on $T \in (0, \valExtendedWall]$ ($\beta \ge \valExtendedBetaLo$), \LeanSym{Bounds.Inflections.lean} certifies a transversality disjunction on every cell of a $10$-band partition of $[\valExtendedBetaLo, 15/2]$: on each cell, every active prefix $B_k(\beta) := \sum_{i=0}^{k-1} \mathrm{bend}_1(\beta \log p_{i+1})$ either has a fixed strict sign ($> 0$ or $< 0$) or has strictly positive logarithmic derivative $\beta B_k'(\beta) = \sum_{i=0}^{k-1} \mathrm{drift}_1(\beta \log p_{i+1}) > 0$ (\LeanSym{Bounds.drift\_at\_zero}). Consequently, every zero of $B_k$ in $[\valExtendedBetaLo, \infty)$ is a strict upward crossing in $\beta$. By connectedness of the closed interval (\LeanSym{after\_crossing} in \LeanSym{BosonicInflection.lean}), once $B_k(a) \ge 0$ we have $B_k(b) > 0$ for all $b > a$, forbidding a second zero and fixing the reversed sign pattern in temperature $T = 1/\beta$. Finally, endpoint sign checks at $\beta \in \{\valBetaInflSixtyLo, \valBetaInflSixtyHi\}$ for $k = 60$ and $\beta \in \{\valBetaInflSixtyOneLo, \valBetaInflSixtyOneHi\}$ for $k = 61$ (\LeanSym{Bounds.margin\_signs}) localize $T_{\mathrm{infl},60}$ and $T_{\mathrm{infl},61}$ to the stated brackets.
\end{proof}

\begin{figure}[t]
  \centering
  \PaperFigCutoffs
  \caption{Sharp finite-prime cutoffs crossing the Hagedorn wall $T = 1$ (dashed horizontal line). Panel~(a) plots the unique bosonic inflection temperature $T_{\mathrm{infl},k}$ for $k = 1, \dots, 65$: subcritical prefixes $1 \le k \le 60$ (crimson circles) inflect below $T = 1$, while supercritical prefixes $k \ge 61$ (navy squares) remain strictly convex throughout $(0, 1]$; the inset resolves the $\valWallExcessPct\%$ wall crossing from $k = 60$ ($p_{60} = 281$, $T_{\mathrm{infl},60} \approx \valTInflSixtyEst$) to $k = 61$ ($p_{61} = 283$, $T_{\mathrm{infl},61} \approx \valTInflSixtyOneEst$). Panel~(b) plots the fermionic Schottky peak temperature $T_{\mathrm{peak},k}$ for $k = 1, \dots, 14$: subcritical peaks $1 \le k \le 9$ (crimson circles) are certified inside $(0, 1)$, crossing $T = 1$ between $p_9 = 23$ and $p_{10} = 29$ so that $C'_{F,k}(T) > 0$ on $(0, 1]$ for all $k \ge 10$ (teal squares illustrate the finite-product peak continuing above $T = 1$).}
  \label{fig:cutoffs}
\end{figure}

\subsection{Finite occupation-capped cutoffs for \texorpdfstring{$m = 3, 4, 5$}{m = 3, 4, 5}}

For any integer occupation cap $m \ge 2$ and prefix length $k \ge 0$, \LeanSym{FiniteOrders.lean} proves that the finite quotient $Z_{m,k}(\beta) = Z_{B,k}(\beta)/Z_{B,k}(m\beta)$ equals the finite occupation-sum product $\prod_{i=0}^{k-1} \sum_{j=0}^{m-1} (p_{i+1}^{-\beta})^j$ (\LeanSym{ZmFin\_product}) and obeys the exact finite scaling identity $C_{m,k}(T) = C_{B,k}(T) - C_{B,k}(T/m)$ for all $T > 0$ (\LeanSym{finite\_capacity\_scaling}), with
\[
  C''_{m,k}(T) = \beta^2 \sum_{i=0}^{k-1} \bigl(\mathrm{bend}_1(\beta \log p_{i+1}) - \mathrm{bend}_1(m\beta \log p_{i+1})\bigr).
\]
Because the subtracted term $-\mathrm{bend}_1(m\beta\log p_{i+1})$ is positive for small primes at moderate $\beta$, finite prefixes of $C_{m,k}$ require slightly more primes than $k_B = 61$ to become globally convex on $(0, 1]$, and small prefixes can already have positive curvature at $T = 1$ while failing convexity at cooler temperatures such as $T = 1/2$.

\begin{theorem}[Sharp finite-order convexity cutoffs, \LeanSym{finite\_\allowbreak mfree\_\allowbreak thresholds}]\label{thm:finite-orders}
Let $p_{63} = 307$ and $p_{66} = 317$. Define $k_c(3) = 66$, $k_c(4) = 63$, and $k_c(5) = 63$. For each $m \in \{3, 4, 5\}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item For every integer $k \ge 0$,
  \begin{gather*}
    \bigl(\forall T \in (0, 1],\; C''_{m,k}(T) > 0\bigr) \iff k \ge k_c(m), \\
    \bigl(C_{m,k} \text{ is strictly convex on } (0, 1]\bigr) \iff k \ge k_c(m).
  \end{gather*}
  \item For every integer $1 \le k < k_c(m)$, $C_{m,k}$ is not convex on $(0, 1]$ and there exists $T \in (0, 1]$ (certified at either $T = 1$ or $T = 1/2$) with $C''_{m,k}(T) < 0$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For each $m \in \{3, 4, 5\}$ and $K = k_c(m) \ge 61$, every mode $i \ge K$ satisfies $\beta \log p_{i+1} \ge 5$ on $\beta \ge 1$, where the order-independent envelope of \LeanSym{Envelope.lean} guarantees $\mathrm{bend}_1(x) - \mathrm{bend}_1(mx) \ge \mathrm{bend}_1(x) - E(\max(6, 3x)) > 0$. An $18$-band cover in \LeanSym{Bounds.FiniteOrders.lean} verifies positivity of the $K$-prime difference sum on $[1, 15/2]$, while $\beta \ge 15/2$ is termwise positive for all modes. Conversely, for every $1 \le k < K$, \LeanSym{Bounds.order\_neg} certifies a strict negative evaluation at either $\beta = 1$ ($T = 1$) or $\beta = 2$ ($T = 1/2$).
\end{proof}

\cref{tab:finite-cutoffs} summarizes the five exact finite-prime thresholds across fermionic, bosonic, and finite-order parastatistical gases, while \cref{tab:constants} compiles all certified numerical enclosures established in the library.

\begin{table}[t]
  \centering
  \caption{Summary of exact finite-prime cutoffs on $(0, 1]$ established in \cref{thm:fermionic-cutoff,thm:bosonic-cutoff,thm:finite-orders}.}
  \label{tab:finite-cutoffs}
  \small
  \PaperTableFiniteCutoffs
\end{table}

\begin{table}[t]
  \centering
  \caption{Certified rational enclosures proved in \LeanSym{PrimonConvexity}. All decimal endpoints are exact rationals and parentheses denote strict inequalities.}
  \label{tab:constants}
  \small
  \PaperTableConstants
\end{table}

\section{General Discrete-Spectrum Extension}\label{sec:general}

The tail step in the proof of \cref{thm:bosonic-cutoff} never uses primality beyond the single energy bound $\log p_{i+1} > x_B^*$. Abstracting that mechanism in \LeanSym{GeneralSpectrum.lean} produces a purely spectral convexity criterion valid for any discrete bosonic system with positive energies (including degenerate spectra, where repeated energies encode mode multiplicity).

Let $\iota$ be an arbitrary index type and $E : \iota \to \R$ an energy assignment. For a finite subset $S \subset \iota$ and $T > 0$, define the finite-spectrum bosonic heat capacity and normalized curvature
\[
  C_{E,S}(T) := \sum_{i \in S} \mathrm{mode}_1(T^{-1} E_i), \qquad
  B_{E,S}(T) := \sum_{i \in S} \mathrm{bend}_1(T^{-1} E_i),
\]
formalized as \LeanSym{spectrumCapacity} and \LeanSym{spectrumBend}. Whenever $E_i > 0$ for all $i \in S$ and $T > 0$, termwise differentiation gives $C_{E,S}''(T) = T^{-2} B_{E,S}(T)$ (\LeanSym{spectrum\_curvature}).

\begin{theorem}[Stability under high-energy bosonic modes, \LeanSym{spectrum\_\allowbreak prefix\_\allowbreak strictConvex}]\label{thm:general-prefix}
Let $c > 0$ be the unique bosonic mode crossing of \cref{prop:mode-zeros-b} (\LeanSym{ModeCrossing (bend 1) c}, so $c = x_B^* \in (\valXBLo, \valXBHi)$), let $R > 0$, and let $P \subseteq S$ be finite index sets with $E_i > 0$ for all $i \in S$. Assume:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=2pt]
  \item $B_{E,P}(T) > 0$ for every $T \in (0, R]$; and
  \item $E_i > R c$ for every $i \in S \setminus P$.
\end{enumerate}
Then $C_{E,S}$ is strictly convex on $(0, R]$.
\end{theorem}

\begin{proof}
For every $T \in (0, R]$ and every $i \in S \setminus P$, condition~(b) gives $T^{-1} E_i \ge R^{-1} E_i > c$. By the mode crossing property of $\mathrm{bend}_1$ at $c$, each added mode contributes $\mathrm{bend}_1(T^{-1} E_i) > 0$ (\LeanSym{spectrum\_gap\_mode}). Hence $B_{E,S}(T) \ge B_{E,P}(T) > 0$, so $C_{E,S}''(T) = T^{-2} B_{E,S}(T) > 0$ for all $T \in (0, R]$, implying strict convexity on $(0, R]$.
\end{proof}

When every mode lies above the energy gap $R x_B^*$, no prefix calculation is needed at all.

\begin{corollary}[Gapped finite spectra, \LeanSym{spectrum\_\allowbreak gap\_\allowbreak strictConvex}]\label{cor:general-gap}
Under the hypotheses of \cref{thm:general-prefix}, if $S$ is nonempty and $E_i > R c$ for all $i \in S$, then $C_{E,S}$ is strictly convex on $(0, R]$. In particular, for $R = 1$, every nonempty finite bosonic spectrum with $E_i \ge \valXBHi$ for all $i \in S$ has strictly convex heat capacity on $(0, 1]$.
\end{corollary}

The same positivity argument lifts directly to infinite discrete spectra once the spectrum-specific convergence and differentiation hypotheses are supplied.

\begin{theorem}[Infinite discrete-spectrum analogue, \LeanSym{spectrum\_\allowbreak series\_\allowbreak strictConvex}]\label{thm:general-series}
Let $c > 0$ satisfy \LeanSym{ModeCrossing (bend 1) c}, let $R > 0$, let $P \subset \iota$ be a finite subset, and let $C : \R \to \R$ be continuous on $(0, R)$. Assume that for every $T \in (0, R)$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=2pt]
  \item $B_{E,P}(T) > 0$, and $E_i > R c$ for all $i \notin P$;
  \item the series $\sum_{i \in \iota} \mathrm{bend}_1(T^{-1} E_i)$ is summable; and
  \item $C''(T) = T^{-2} \sum_{i \in \iota} \mathrm{bend}_1(T^{-1} E_i)$.
\end{enumerate}
Then $C$ is strictly convex on $(0, R)$.
\end{theorem}

\begin{proof}
For every $T \in (0, R)$ and every $i \notin P$, we have $T^{-1} E_i > R^{-1}(R c) = c$, so $\mathrm{bend}_1(T^{-1} E_i) > 0$. By summability, the full series dominates the finite prefix sum $B_{E,P}(T) > 0$, giving $C''(T) > 0$ throughout $(0, R)$.
\end{proof}

\section{Formal Verification and Reproducibility}\label{sec:verification}

\subsection{Kernel-checked numerical certificates}

Every numerical bound in this manuscript is certified internally inside Lean~4's kernel without invoking any external floating-point solver or oracle. The arithmetic backend in \LeanSym{PrimonConvexity/Bounds/} represents real intervals using natural-number dyadic-free fixed-point endpoints scaled by $10^{18}$ (\LeanSym{Bounds.Arithmetic.lean}) with proved outward rounding on every addition, multiplication, and division. Exponentials are enclosed via binary range reduction and the degree-nine Taylor polynomial with a proved remainder term (\LeanSym{Bounds.Exp.lean}). Candidate prime tables up to $p_{1250} = 10177$ are verified inside Lean for primality, completeness of intervening gaps, and two-sided logarithm enclosures (\LeanSym{Bounds.Primes.lean}). Chained band partitions share exact rational boundaries between adjacent cells, so kernel reduction via \LeanSym{decide +kernel} proves the resulting inequalities for every real temperature in the continuous interval. Infinite tails beyond finite prefix sums are controlled analytically by the telescoping inverse-cube estimate of \LeanSym{CubicTail.lean} ($\sum_{i > k} p_i^{-3} \le 1/(2 p_k^2)$) and the exponential bosonic tail estimates of \LeanSym{BosonTail.lean}.

\subsection{Verification certificate and companion context}

The complete formalization resides in the standalone Lean~4.34.1~\cite{demoura2021} package \LeanSym{PrimonConvexity}, built against Mathlib~\cite{mathlib2020} commit \LeanSym{d13f23b723b8a846827a245b89c10fc7d3f11612}. The library comprises $48$ Lean modules totaling $5{,}715$ lines, plus the $71$-line standalone axiom audit \LeanSym{VerifyAxioms.lean} ($5{,}786$ Lean lines across $49$ files in total).

The package passes four independent verification checks with zero errors, zero warnings, zero \LeanSym{sorry}s, zero custom axioms, and zero \LeanSym{maxHeartbeats} overrides:
\begin{enumerate}[leftmargin=2.1em,itemsep=2pt]
  \item \emph{Clean build.} \LeanSym{lake build} compiles all $48$ library modules across $3{,}291$ jobs with exit status $0$.
  \item \emph{Axiom audit.} \LeanSym{lake env lean VerifyAxioms.lean} verifies that all $99$ named public results depend on exactly \LeanSym{[propext, Classical.choice, Quot.sound]} and scans all $851$ theorem declarations across the $48$ library modules, confirming no additional axiom dependencies anywhere in the library.
  \item \emph{Independent kernel replay.} \LeanSym{lake env leanchecker -v PrimonConvexity} replays all $48$ compiled modules directly through Lean's kernel checker with exit status $0$, matching the source inventory one-to-one.
  \item \emph{Deterministic source digest.} The SHA-256 checksum of the sorted per-file SHA-256 digest list over all $49$ Lean files (reproduced at the package root via \LeanSym{git ls-files '*.lean' | LC\_ALL=C sort | xargs shasum -a 256 | shasum -a 256}) is
  \[
    \texttt{\small ac1db496c5a2d02afc985d73a994f7d02c5ba21f14cf3b4dc778c0432db13b92}.
  \]
\end{enumerate}
The complete Lean~4 source archive and verification records are archived publicly at \url{https://github.com/9mdlr975/primon-convexity} at release commit
\[
  \texttt{\small a85208e2550344836f9635abac12b99bd587600d}.
\]

\begin{remark}[Relation to parity-sector primon thermodynamics]
In a companion study of fermion-parity-projected primon gases (\LeanSym{PrimonParity}), comparing the even-parity and odd-parity heat capacities $C_+ - C_-$ (governed by Liouville and M{\"o}bius arithmetic weights) reveals a markedly different finite-prime onset: parity reversal already appears at $k^* = 2$ primes for the rational gas, with a single global sign change below $T = 1$, and unboundedly many reversals occur for totally real quadratic number fields. By contrast, unprojected heat-capacity shape transitions require much deeper prime prefixes: $k_F = 10$ ($p_{10} = 29$) for fermionic monotonicity, $k_B = 61$ ($p_{61} = 283$) for bosonic convexity, and $k_c(3) = 66$, $k_c(4) = k_c(5) = 63$ for finite Gentile occupation caps. Together, these two studies map both the parity-projected and unprojected thermodynamic geometry of arithmetic quantum gases.
\end{remark}

\bibliographystyle{plain}
\bibliography{references}

\end{document}